\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=25mm,top=26mm,bottom=26mm,headheight=14pt,headsep=5mm,footskip=11mm]{geometry}
\usepackage{enumitem,needspace,xcolor,fancyhdr}
\definecolor{ink}{HTML}{1D4655}
\usepackage[colorlinks=true,allcolors=ink,linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Regulators near a square and small odd class numbers from bounded prime clusters},
  pdfauthor={Qian Feng},pdflang={en}}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[3]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\eps}{\varepsilon}
\newcommand{\N}{\operatorname{N}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\calP}{\mathcal P}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\one}{\mathbf{1}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\htp}{\operatorname{ht}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\PP}{\mathbb P}
\newcommand{\calB}{\mathcal B}
\newcommand{\av}{\operatorname{Av}}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\HH}{\mathcal H}
\newcommand{\HHd}{\mathcal H_D}
\newcommand{\om}{\mathfrak a}
\newcommand{\pr}{\mathfrak p}
\newcommand{\Nm}{\mathrm N}
\title{Regulators near a square and small odd class numbers\\from bounded prime clusters}
\author{Qian Feng}
\date{\normalsize 18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix an integer $g$ with $|g|\ge2$, set
$D_t=t^2-4g$ and $\gamma_t=(t+\sqrt{D_t})/2$, and let
$K_t=\Q(\sqrt{D_t})$ for $T<t\le2T$ with $(t,g)=1$.
For any fixed $A,B>0$, outside
$O_{g,A,B}(T/(\log T)^A)$ parameters, every
$\alpha\in\mathcal O_{K_t}$ with
$0<|\N\alpha|\le(\log T)^B$ and
$|u(\alpha)|\le c_{g,A,B}(\log T)^{5/2}
\sqrt{\log_3 T}/\log_2 T$ is a rational multiple of a power of
$\gamma_t$. Here $u(\alpha)=\frac12\log|\alpha/\bar\alpha|$.
Consequently, almost all fields in
the family satisfy
$R(K_t)\gg(\log T)^{5/2}\sqrt{\log_3 T}/\log_2 T$.
Here $R(K_t)$ is the regulator and $\log_j$ is the $j$th iterated
logarithm. We also bound the sum of $h(K_t)^k$ over the family for
every fixed $k>0$.

When $g=\nu^2$ with $\nu\ge2$ nonsquare, a square sieve gives a
stronger regulator bound when $D_t$ is fundamental and the ordinary
class number is odd. Given fixed $s\ge1$ and $0<\eps<1$, every
sufficiently large $X$ admits at least $\sqrt X/(\log X)^C$
pairwise disjoint intervals of a fixed length $H$, with $C,H$
depending only on $s,\eps$. Each contains two disjoint sets of $s$
primes congruent to $3\bmod4$. Every cross-pair product $D=pq$ is
a fundamental discriminant in $(X,2X]$ with odd ordinary class
number, and all $s^2$ products satisfy
\[
 h_D\ll_{s,\eps}
  \frac{\sqrt D\,\sqrt{\log_2 D}}
  {(\log D)^{5/2}(\log_3 D)^{1-\eps}}.
\]
Under the analytic hypotheses stated in Section~16 and for every
fixed $\lambda>8/5$, the proportion of split primes in the interval
$(X^\lambda,2X^\lambda]$ that are principal is
$(1+O_\lambda(X^{-\eta}))/h_D$ for some $\eta>0$. For all but at
most $X^{1/3+o(1)}$ discriminants in the constructed family, $h_D=1$
if and only if the finite norm-$3$ test count is $1$ or $2$.
Neither result settles whether infinitely many real quadratic fields
have class number one.
\end{abstract}
\medskip

\section{From a fixed norm to prime pairs}
For a positive fundamental discriminant $D$, write $h_D$ for the
ordinary class number, $R_D$ for the regulator, and $\chi_D$ for
the associated quadratic character. Dirichlet's formula
$2h_D R_D=\sqrt D\,L(1,\chi_D)$ shows how a large regulator and a
small $L$-value combine to give a small class number. We consider
$D=pq$ for distinct primes $p,q\equiv3\pmod4$ with
$8\mid(p-q)$. Set $t=(p+q)/2$ and $\nu=|p-q|/4$, so
$D=t^2-4\nu^2$. The algebraic integer $(t+\sqrt D)/2$ has norm
$\nu^2$. A uniform bound on the prime gap leaves only finitely many
possible values of $\nu$. We choose the shifts so that each such
$\nu$ is nonsquare. When the ordinary class number is odd, the
principal ideal of norm $\nu^2$ then yields a principal ideal of norm
$\nu$, allowing us to apply the stronger regulator estimate.

Part I bounds the exceptional traces for each fixed norm. Part II
uses a partitioned prime sieve and prescribes quadratic symbols at
small primes to make the associated Euler products small. After
removing the exceptional traces, enough disjoint clusters remain for
the regulator and class-number bounds to hold simultaneously for all
$s^2$ cross pairs (Corollary~\ref{cluster-cor:cluster}). Part III
gives a conditional asymptotic for principal splitting and a separate
finite criterion for class number one.

\part{Fixed norms and the regulator}
\section{Small elements and regulators in quadratic orders}

All logarithms are natural, and $\log_j$ means $j$ iterations of
the logarithm. For a fixed integer $g$ with $|g|\ge2$ put
\[
 D_t=t^2-4g,\qquad \gamma_t=(t+\sqrt{D_t})/2,\qquad
 \OO_t=\Z[\gamma_t],\qquad K_t=\Q(\gamma_t).
\]
We consider $T<t\le2T$, $(t,g)=1$, for sufficiently large $T$.
Then $D_t>0$ is nonsquare and $\OO_t$ is the order of
discriminant $D_t$. Let $\OO_{K_t}$ be the maximal order, $\Delta_t$
its discriminant, and $R(K_t)$ its regulator. Write
\[
 L=\log T,\qquad
 \mathcal R(T)=\frac{L^{5/2}\sqrt{\log\log L}}{\log L},\qquad
 u(\alpha)=\tfrac12\log|\alpha/\bar\alpha|.
\]
We use the embedding with $\sqrt{D_t}>0$. The norm $\N$ is signed.

\begin{theorem}\label{norm-thm:main}
Fix $A,B>0$. There is a constant $c=c(g,A,B)>0$ such that
except for $O_{g,A,B}(T/L^A)$ parameters in the above range,
\begin{equation}\label{norm-eq:main}
 \alpha\in\OO_{K_t},\quad 0<|\N\alpha|\le L^B,\quad
 |u(\alpha)|\le c\mathcal R(T)
 \quad\Longrightarrow\quad
 \alpha\in\Q^\times\gamma_t^\Z .
\end{equation}
In particular $R(K_t)>c\mathcal R(T)$.
\end{theorem}

Yamamoto \cite{Yamamoto} and Reiter \cite[Theorem 1.7]{Reiter}
bound regulators from below under hypotheses on principal ideals.
For one fixed norm satisfying their respective hypotheses, the bound
has order $(\log D)^2$ in the field discriminant $D$.
Theorem~\ref{norm-thm:main} gives a stronger bound for almost all
traces in a fixed family and quantifies the exceptions.

For almost all positive nonsquare integers $D$, the least solution
$\epsilon=x+y\sqrt D>1$ of $x^2-Dy^2=1$ satisfies
$\log\epsilon\gg(\log D)^{3/2}/\sqrt{\log_2 D}$
by Diao \cite[Theorem 1.3 and Corollary 1.4]{Diao}.
For $D_t\asymp X$ there are only $\asymp_g\sqrt X$ traces, so the
general exceptional set could contain the entire family.
We use $\gamma_t$ to reduce the real height at the cost of high
powers of the primes dividing $g$. The resulting determinant is a
finite-place analogue of Diao's two rows of Taylor weights
\cite[Section 4.3]{Diao}. Two ways of counting the resulting
polynomial values lead to different iterated logarithms.

\begin{corollary}\label{norm-cor:avg}
For every fixed integer $g$ with $|g|\ge2$ and every fixed real $k>0$,
\begin{equation}\label{norm-eq:avg}
 \sum_{\substack{T<t\le2T\\(t,g)=1}}h(K_t)^k
 \ll_{g,k} T\left(\frac{T\log_2 T}{(\log T)^{5/2}\sqrt{\log_3 T}}\right)^k .
\end{equation}
Here $h$ is the ordinary class number. We count a field once for
each trace $t$ that gives rise to it.
\end{corollary}

We first prove a result for the order. For $K\ge1$ define
\[
 \mathcal H(K)=\frac{L\log\log L}{K^2\log L}.
\]
The scale $K$ controls the number of powers of $\gamma_t$ needed
to reduce a given element.

\begin{theorem}\label{norm-thm:order}
There are positive constants $c_0,c_1$ depending only on $g$.
For
\[
 1\le K\le c_0\frac{\sqrt{L\log\log L}}{\log L},\qquad
 1\le Y\le \exp(c_1\mathcal H(K)),
\]
at most $O_g(T\exp(-c_1\mathcal H(K)))$ parameters admit
an element outside $\Q^\times\gamma_t^\Z$ with
\begin{equation}\label{norm-eq:norm}
 \alpha\in\OO_t,\qquad 0<|\N\alpha|\le Y,\qquad |u(\alpha)|\le KL^2.
\end{equation}
\end{theorem}

\subsection{The additional saving for nonsquare norms}

In the next two statements and in Corollary~\ref{norm-cor:odd}, assume
$g=\nu^2$ with an integer $\nu\ge2$. A nonsquare norm means a
nonzero signed norm outside $\Q^{\times2}$, including negative norms.
All elements of $\Q^\times\gamma_t^\Z$ have square norm.
We may therefore use the same reduction for every element counted below.

\begin{theorem}\label{norm-thm:norm}
There are positive constants $c_0,c_1$ depending at most on $g$.
For $T$ sufficiently large and
\[
 1\le K\le c_0\sqrt{L/\log L},\qquad
 1\le Y\le \exp(c_1 L/K^2),
\]
the number of integers $T<t\le2T$ with $(t,g)=1$ for which
there is an $\alpha\in\OO_t$ satisfying
\begin{equation}\label{norm-eq:nsnorm}
 0<|\N\alpha|\le Y,\qquad \N\alpha\notin\Q^{\times2},
 \qquad |u(\alpha)|\le K L^2
\end{equation}
is
\begin{equation}\label{norm-eq:count}
 \ll_g T\exp(-c_1 L/K^2).
\end{equation}
The norm is the signed field norm. All orders are allowed, including
nonmaximal orders.
\end{theorem}

\begin{corollary}\label{norm-cor:polylog}
For any $A,B>0$, except for $O_{g,A,B}(T/L^A)$ of these parameters,
all $\alpha\in\OO_t$ of nonsquare norm of absolute value at most
$L^B$ satisfy
\[
 |u(\alpha)|> c_{g,A,B}\frac{L^{5/2}}{\sqrt{\log L}}.
\]
In particular, if at least one such norm is represented, the
regulator of the order is greater than
$2c_{g,A,B} L^{5/2}/\sqrt{\log L}$.
\end{corollary}
\begin{proof}
Take $K=\delta\sqrt{L/\log L}$ with $\delta>0$ small enough that
$c_1/\delta^2\ge\max(A,B)$ and $\delta\le c_0$.
Let $\epsilon>1$ generate the units modulo signs. If $\N\epsilon=1$,
multiply the given element by a power of $\epsilon$ to obtain the
same norm with $|u|\le(\log\epsilon)/2$. If $\N\epsilon=-1$, the
unit itself has nonsquare norm, so $\log\epsilon>KL^2$.
Taking $c_{g,A,B}=\delta/2$ suffices in both cases.
\end{proof}

\begin{corollary}\label{norm-cor:odd}
Let $g=\nu^2$ with $\nu\ge2$ nonsquare. For each $A>0$, apart
from $O_{g,A}(T/L^A)$ parameters, if $D_t$ is fundamental and the
ordinary class number is odd, then
\begin{equation}\label{norm-eq:reg}
 R(K_t)\gg_{g,A}(\log D_t)^{5/2}/\sqrt{\log_2 D_t}.
\end{equation}
It suffices that $(\nu,\gamma_t)$ be principal in $\OO_t$
when $D_t$ is fundamental.
\end{corollary}

The square sieve will use specialization at $t=2\nu$, where the
binary norm form degenerates. This gives a class-number application
to $D_t=pq$ with $p,q$ prime and $|p-q|=4\nu$. We leave the
production of such pairs with small $L$-values to a separate argument.
Sections~\ref{norm-sec:reduction} and~\ref{norm-sec:determinant} work for
either sign of $g$. Sections~\ref{norm-sec:support}--\ref{norm-sec:field}
handle arbitrary norms and Section~\ref{norm-sec:squares} treats the
specialization.

\section{Reducing the real height}\label{norm-sec:reduction}

Throughout this section and the next four, let $g$ be any signed
integer with $|g|\ge2$. Fix $T<t\le2T$ with $(t,g)=1$, and write
$\gamma=\gamma_t$. We use the identities
\[
 \gamma^2=t\gamma-g,\qquad
 \N(a+b\gamma)=a^2+tab+gb^2.
\]
The first identity supplies a large modulus. The second will show that,
on each auxiliary curve, the prime divisors of a certain polynomial
value lie in a fixed finite set.

\begin{lemma}\label{norm-lem:reduce}
If \eqref{norm-eq:norm} holds and $\alpha\notin\Q^\times\gamma^\Z$, write $m=\N\alpha$. There are integers
$j,c,a,b$ with
\[
 0\le j\le 3KL,\qquad 1\le c\mid |m|,\qquad
 \gcd(a,b)=1,\quad ab\ne0,
\]
such that, with $H=|g|^j$ and $C=mg^j/c^2$,
\begin{align}
 a^2+tab+g b^2&=C\in\Z\setminus\{0\},
       \label{norm-eq:quad}\\
 |ab|&\ll_g |C|/T,\qquad |a|,|b|\ll_g\sqrt{|C|}.
       \label{norm-eq:small}
\end{align}
\end{lemma}
\begin{proof}
Replace $\alpha$ by its conjugate if necessary so that $u(\alpha)\le0$.
Since $\lambda=u(\gamma)=\log(\gamma/\sqrt{|g|})=L+O_g(1)>0$, the integer
$j=\lceil-u(\alpha)/\lambda\rceil$ is in the indicated range.
For $\beta=\alpha\gamma^j$, put $\rho=\exp(u(\beta))$.
We have $1\le\rho<\gamma/\sqrt{|g|}\ll_g T$ and
\[
 |\beta|=\sqrt{|m|H}\,\rho,\qquad
 |\bar\beta|=\sqrt{|m|H}/\rho.
\]
Write $\beta=A+B\gamma$ with integers $A,B$. Since
$\gamma-\bar\gamma=\sqrt{D_t}\asymp T$ and $\bar\gamma=g/\gamma$,
\begin{align*}
 |B|&=\frac{|\beta-\bar\beta|}{\sqrt{D_t}}
             \ll_g\sqrt{|m|H}\,\rho/T,\\
 |A|&=\frac{|\gamma\bar\beta-\bar\gamma\beta|}{\sqrt{D_t}}
             \ll_g\sqrt{|m|H}\,(\rho^{-1}+\rho/T^2)
             \ll_g\sqrt{|m|H}/\rho .
\end{align*}
The content $c=\gcd(A,B)$ divides both coefficients of
$\bar\alpha\beta=m\gamma^j$. The element $\gamma^j$ has content one.
Indeed any prime in its content divides $g$ by taking norms,
whereas for $j\ge1$ we have
$\gamma^j\equiv t^{j-1}\gamma\bmod\ell\OO_t$ at every $\ell\mid g$.
This is nonzero since $(t,g)=1$ and $(1,\gamma)$ is an integral
basis of the order. The assertion for $j=0$ is immediate.
It follows that $c\mid |m|$. Divide $A,B$ by $c$ to obtain $a,b$.
Taking norms gives \eqref{norm-eq:quad}, and the bounds above give
\eqref{norm-eq:small}. If either coefficient vanished,
$\alpha$ or its conjugate would lie in $\Q^\times\gamma^\Z$.
This set is closed under conjugation since $\bar\gamma=g/\gamma$.
\end{proof}

The product bound in \eqref{norm-eq:small} saves a factor of $T$
relative to $|C|$. This saving must be retained in the determinant
estimate, including when the two coefficients have very different
magnitudes.

\section{A determinant over the primes dividing the norm}\label{norm-sec:determinant}

For a prime $\ell$ write $v_\ell$ for the normalized valuation.
Fix $m,j,c,H,C$ in Lemma~\ref{norm-lem:reduce}. Take an integer $d\ge1$,
put $n=2(d+1)$, and let $M=|g|^r$ with $r\ge1$.
We use rows
\begin{equation}\label{norm-eq:row}
 (a,at,\ldots,at^d,\ b,bt,\ldots,bt^d)
\end{equation}
from primitive solutions of \eqref{norm-eq:quad} in one residue class
$t\equiv t_0\bmod M$. Define
\[
 q_\ell=\max(0,v_\ell(H)-v_\ell(|m|))\qquad(\ell\mid g).
\]
We have $q_\ell\le v_\ell(C)$ by $c\mid |m|$.

\begin{lemma}\label{norm-lem:det}
For each residue class the rows can be divided into at most
$2^{\omega(|g|)}$ sets, where $\omega$ counts distinct prime factors.
For any determinant $\Delta$ of $n$ rows in one such set,
if $\Delta\ne0$, then
\begin{equation}\label{norm-eq:lower}
 \log|\Delta|\ge d(d+1)\log M+
     (d+1)(\log H-\log|m|)-\frac{(\log H)^2}{4\log M}.
\end{equation}
\end{lemma}
\begin{proof}
First fix $\ell\mid g$ and put $p_\ell=v_\ell(M)>0$.
When $q_\ell>0$, reduction of \eqref{norm-eq:quad} modulo $\ell$
shows that $b$ is a unit, since otherwise $\ell\mid a,b$.
Put $z=a/b$. The roots of
\[
 z^2+t z+g=0\bmod\ell
\]
are $0,-t_0$, distinct and simple even at $\ell=2$ when it occurs.
Partition the rows according to this root. For either choice there is
a power series $f(U)\in\Z_\ell[[U]]$ with
\[
 f(U)^2+(t_0+U)f(U)+g=0
\]
having the prescribed reduction at $U=0$. Indeed first lift the
constant term by Hensel's lemma and then solve recursively for
the coefficients, dividing by the unit $2f(0)+t_0$.
The series converges at $U=t-t_0\in\ell\Z_\ell$.
As $z$ and $f(t-t_0)$ reduce to the same simple root, their
difference is divisible by $\ell^{q_\ell}$. Explicitly, the other
factor $z+f(t-t_0)+t$ is a unit. We may write
\begin{equation}\label{norm-eq:papprox}
 z=f(t-t_0)+\ell^{q_\ell}e,\qquad e\in\Z_\ell.
\end{equation}

If $q_\ell=0$, separate rows with $b$ a unit from the rest.
In the first part use $z=a/b$, and in the second use $z=b/a$
with $a$ a unit. Equation \eqref{norm-eq:papprox} holds with $f=0$.
Refine the partitions over the primes of $g$, using at most the
claimed number of sets.

In one set divide each row by the corresponding unit and interchange
the blocks if needed. The determinant has unchanged valuation. Its
columns are evaluations of $t^i$ and $z t^i$ for $0\le i\le d$.
Write $t=t_0+Mv$. By \eqref{norm-eq:papprox} every column is an
$\ell$-adically convergent linear combination over $\Z_\ell$ of
the columns obtained by evaluating
\[
 M^i v^i,\qquad \ell^{q_\ell} M^i e v^i\qquad(i\ge0).
\]
In a nonzero term of the multilinear expansion the $n$ chosen
columns must be distinct. This reasoning is valid first for finite
truncations and then by continuity. If $s$ columns are from the
second row of weights, their combined valuation with the others
is at least
\begin{align*}
 &\frac{p_\ell}{2}
     \big((n-s)(n-s-1)+s(s-1)\big)+s q_\ell\\
 &\hspace{8mm}=d(d+1)p_\ell+(d+1)q_\ell
   -\frac{q_\ell^2}{4p_\ell}
   +p_\ell\left(d+1-s-\frac{q_\ell}{2p_\ell}\right)^2 .
\end{align*}
Drop the square. Summing these valuation bounds against $\log\ell$
gives \eqref{norm-eq:lower}, since
\[
 \sum_{\ell\mid g}q_\ell\log\ell\ge\log H-\log|m|,\qquad
 \sum_{\ell\mid g}\frac{q_\ell^2\log\ell}{p_\ell}
 \le\frac{(\log H)^2}{\log M}.
\]
The last inequality uses the common base $|g|$ of $H$ and $M$.
The form of the two-row minimization is the one in
\cite[Section 4.3]{Diao}. Here linearity in $z$ gives the two
rows directly.
\end{proof}

\begin{lemma}\label{norm-lem:aux}
Let $C_*=4\log |g|+1$ and
\begin{equation}\label{norm-eq:choices}
 d=\lceil 8 C_*^2 K^2\rceil,\qquad
 r=\left\lfloor(1-1/(4d))L/\log |g|\right\rfloor,\qquad
 M=|g|^r,\qquad U=T/M.
\end{equation}
Suppose $K\le\sqrt{L/\log L}$ and $\log Y\le L/16$.
For each fixed $m,j,c$ and residue class as above, the solutions
of \eqref{norm-eq:quad}--\eqref{norm-eq:small} arising in Lemma~\ref{norm-lem:reduce}
are contained in a union of $O_g((KL)^2)$ equations
\begin{equation}\label{norm-eq:curve}
 a F(t)+b G(t)=0.
\end{equation}
In each equation $F,G\in\Z[t]$ are not both zero, of degrees at
most $d$ and with logarithmic coefficient heights $O_g(L^3)$.
\end{lemma}
\begin{proof}
In addition to the partition in Lemma~\ref{norm-lem:det}, divide
$|a|$ and $|b|$ into dyadic intervals $[A,2A)$ and $[B,2B)$.
By \eqref{norm-eq:small} and $\log H\le C_* K L$ this needs at most
$O_g((KL)^2)$ pairs. For a nonempty part,
$AB\ll_g HY/T$. By expansion of the determinant of \eqref{norm-eq:row},
a nonzero determinant from this part satisfies
\[
 \log|\Delta|\le d(d+1)L+
 (d+1)(\log H+\log Y-L)+O_g(d^2+d\log(2d)).
\]
In fact the product of the column bounds is at most
$(4AB)^{d+1}(2T)^{d(d+1)}$ and there are $n!$ terms.
Subtract this upper bound from the lower bound \eqref{norm-eq:lower}.
As $\log M\ge L/2$ and $\log U\le L/(4d)+\log |g|$,
the difference is at least
\begin{align*}
 &(d+1)(L-2\log Y-d\log U)-\frac{(\log H)^2}{4\log M}-O_g(d^2)\\
 &\qquad\ge (d+1)\frac{5L}{8}
       -\frac{C_*^2 K^2L}{2}-O_g(d^2)>0
\end{align*}
for large $T$, uniformly since $d=o_g(L)$. Hence the rows in
each part have rank less than $n$. The same holds if there are
fewer than $n$ rows. Take a maximal independent set and a nonzero
kernel vector formed by minors on a maximal nonsingular submatrix
and one extra column. This gives \eqref{norm-eq:curve}. The logs of the
absolute nonzero entries are $O_g((d+K)L)$, so the logarithmic
height of the minors is $O_g(d(d+K)L)=O_g(L^3)$.
\end{proof}

\section{Polynomial values supported on a set of primes}\label{norm-sec:support}

Let the height of an integral polynomial be the logarithm of the
maximum of $2$ and the absolute values of its coefficients.
We require a bound uniform in the prime set and polynomial.
The degree can grow. A separate union bound over the roots for
each prime would introduce a large power of the degree. Averaging
the root choices will avoid this loss.

\begin{lemma}\label{norm-lem:smooth}
Fix $b_0\ge2$. Let $L$ be sufficiently large and
$L^2\le U\le e^L$. Let $S$ be a set of at most $L^{b_0}$ primes.
Let $V\in\Z[x]$ be a nonconstant polynomial of degree and height
at most $L^{b_0}$. In any interval of length at most $U$ inside
$[-3U,3U]$, the number of integers $u$ for which $V(u)$ is nonzero
and all its prime factors belong to $S$ is at most
\begin{equation}\label{norm-eq:sieve}
 \ll_{b_0} L^{C} U
       \exp\left(-c\frac{\log U\log\log L}{\log L}\right)
\end{equation}
for constants $C,c>0$ depending only on $b_0$.
\end{lemma}
\begin{proof}
Divide out the content. We may assume $V$ primitive, of degree
$e\ge1$. At the real place, discard the $O(e\sqrt U)$ integers
within distance $\sqrt U$ of any complex root. At all remaining
integers,
\[
 U^{e/2}\le |V(u)|,\qquad
 \log |V(u)|\ll L^{b_0+2}.
\]

For each $p\in S$ write $V(x)=a_e\prod_{i=1}^e(x-\xi_{p,i})$
in a splitting field over $\Q_p$, and use the valuation with
$v_p(p)=1$. Multiplicativity of the Gauss norm gives
\[
 v_p(a_e)+\sum_i\min(0,v_p(\xi_{p,i}))=0.
\]
For example, this follows by scaling each linear factor to have
integral coefficients with at least one unit, then multiplying
their nonzero reductions. Nonintegral roots have
$v_p(u-\xi_{p,i})=v_p(\xi_{p,i})$ for integral $u$.
Put $m_{p,i}(u)=0$ for those roots, and for integral roots put
$m_{p,i}(u)=\lceil v_p(u-\xi_{p,i})\rceil$. At $V(u)\ne0$,
\begin{equation}\label{norm-eq:roots}
 v_p(V(u))\le\sum_i m_{p,i}(u),\qquad
 m_{p,i}(u)\le v_p(V(u))+1.
\end{equation}
For each $a\ge1$ the condition $m_{p,i}(u)\ge a$ restricts $u$
to at most one residue class modulo $p^a$. Indeed for two such
integers the valuation of their difference is $>a-1$, hence
at least $a$.

Choose one index $i(p)$ uniformly from $\{1,\ldots,e\}$ at
each prime. For each retained $u$ with the required prime support,
the random variable
\[
 Z(u)=\sum_{p\in S}m_{p,i(p)}(u)\log p
\]
has expectation at least $\log |V(u)|/e\ge \frac12\log U$.
Also, $Z(u)\le2\log|V(u)|$ since a positive summand requires
$p\mid V(u)$. It follows that
$\mathbb P(Z(u)\ge\frac14\log U)\gg L^{-b_0-2}$.
Thus we need only bound the count of such events for
\emph{any one fixed collection} of indices, at a polynomial
cost in $L$.

For each $p\in S$ take the first $a$ with $p^a>\sqrt U$.
By the residue class property, the condition $m_{p,i(p)}(u)\ge a$
costs at most $\sqrt U+1$ integers. After discarding all these,
if $Z(u)\ge\frac14\log U$ we can multiply some of the factors
$p^{m_{p,i(p)}(u)}$, stopping at the first product $n\ge U^{1/4}$.
Then $n\le U^{3/4}$. For any given $n$ the conditions on $u$
imply at most one residue class modulo $n$ by the Chinese remainder
theorem. The count left is therefore at most
\[
 2U\sum_{\substack{n\ge U^{1/4}\\p\mid n\Rightarrow p\in S}}\frac1n
 \le 2U^{1-\delta/4}\prod_{p\in S}(1-p^{-1+\delta})^{-1},
 \qquad \delta=\frac{\log\log L}{8b_0\log L}.
\]
The logarithm of the product is $O_{b_0}(\log L)$.
For $p\le L^{2b_0}$ use $p^\delta\le(\log L)^{1/4}$ and
$\sum_{p\le L^{2b_0}}1/p\ll_{b_0}\log\log L$. The remaining
primes contribute $O(1)$ by the cardinality bound on $S$.
Including both sets of discarded integers and the cost of averaging
proves \eqref{norm-eq:sieve}.
\end{proof}

\section{The constant-norm case and the exceptional count}

\begin{lemma}\label{norm-lem:support}
For each equation \eqref{norm-eq:curve} the following alternatives
suffice to cover all parameter values from Lemma~\ref{norm-lem:reduce}.
\begin{enumerate}
\item There are at most $d$ values of $t$ discarded when removing a
common factor of the polynomials.
\item The element $\alpha$ lies in $\Q^\times\gamma_t^\Z$.
\item There is a nonconstant integral polynomial $P$ of degree
$\le2d+1$ and height $O_g(L^5)$ and a set $S$ of $O_g(L^7)$ primes,
both fixed for the equation and $C$, such that $P(t)\ne0$ has
all its prime factors in $S$.
\end{enumerate}
\end{lemma}
\begin{proof}
Cancel the primitive common polynomial divisor over $\Q$ of
$F,G$, discarding its integral zeros. Retain the notation $F,G$
for the integral quotients. The height of either nonzero quotient
is $O_g(L^4)$. Indeed all roots of a factor are bounded by
$1+\exp(O_g(L^3))$ in absolute value and its leading coefficient
divides that of the original polynomial. At any solution
$ab\ne0$, so if one polynomial is identically zero we have no
remaining solutions. By the resultant identity, an integer
$R\ne0$ of $\log(2|R|)\ll_g L^6$ belongs to $(F,G)\subset\Z[t]$.
For two nonconstant polynomials take the resultant and bound the
Sylvester determinant directly. If a polynomial is constant use
that constant.

Since $(a,b)=1$ and $aF(t)+bG(t)=0$,
$(F(t),G(t))=w(b,-a)$ for an integer $w\ne0$ dividing $R$.
Consequently
\begin{equation}\label{norm-eq:poly}
 P(t)=G(t)^2-tF(t)G(t)+gF(t)^2=C w^2 .
\end{equation}
For nonconstant $P$ the third alternative follows by taking the
prime divisors of $CR$, since $\log|C|\ll_g KL$.
If $P$ is zero there are no remaining solutions.

Suppose $P$ is a nonzero constant. In $\Q[z,z^{-1}]$ make the
substitution $x=z+g/z$. Then
\[
 (G(x)-zF(x))(G(x)-(g/z)F(x))=P(x)\in\Q^\times.
\]
Both Laurent polynomials are units. The smallest and largest
exponents in a product add, so the first factor is $qz^v$
with $q\in\Q^\times$, $v\in\Z$. At $z=\gamma_t$ this gives
\[
 -w(a+b\gamma_t)=q\gamma_t^v.
\]
As $c(a+b\gamma_t)=\alpha\gamma_t^j$ up to conjugating
$\alpha$ as in Lemma~\ref{norm-lem:reduce}, the second alternative
follows. This argument is also valid for negative $g$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{norm-thm:order}]
Use Lemma~\ref{norm-lem:aux}. With $D_*=8C_*^2+1$ we have
\[
 d\le D_*K^2,\qquad
 \log U\ge L/(4D_*K^2).
\]
Take $c_0$ small, so that $K\le\sqrt{L/\log L}$ and
$U\ge L^2$ for all sufficiently large $L$. Take $c_1\le1/32$,
so $\log Y\le L/16$.

In a fixed class $0\le t_0<M$ the third alternative of
Lemma~\ref{norm-lem:support} gives the polynomial $V(u)=P(t_0+Mu)$
in the integer parameter $u=(t-t_0)/M$. Its degree and height
and the cardinality of the prime set all satisfy the conditions
of Lemma~\ref{norm-lem:smooth} with $b_0=10$ for sufficiently large $T$.
The interval of $u$ has length $U$ and $|u|\le3U$. Hence for
each curve, including the discarded common zeros, the count is
\[
 \ll_g L^{C'} U\exp(-c_2\mathcal H(K))
\]
for constants $C',c_2>0$ depending at most on $g$. We decreased
$c_2$ if needed to absorb the $d$ zeros. The second alternative
of Lemma~\ref{norm-lem:support} is excluded by hypothesis.

Multiply this by $O_g(Y^2(KL)^3M)$, counting $m,c,j$, residue
classes and all curves. Since $UM=T$, we obtain
\[
 \ll_g T L^{C'+6} Y^2\exp(-c_2\mathcal H(K)).
\]
Choose $c_1\le c_2/8$ and then $c_0$ sufficiently small, using
$\mathcal H(K)\ge c_0^{-2}\log L$ to absorb $L^{C'+6}$.
This proves the theorem.
\end{proof}

\section{Passage to fields and moments of class numbers}\label{norm-sec:field}

Write $D_t=f_t^2\Delta_t$, where $f_t=[\OO_{K_t}:\OO_t]$.
We first remove large values of $f_t$.

\begin{lemma}\label{norm-lem:conductor}
For $2\le F\le T^{2/3}$ we have
\[
 \#\{T<t\le2T:f_t>F\}
 \ll_g \frac{T\log(2F)}{F}+T^{2/3}\log T.
\]
Also a given discriminant $\Delta_t$ occurs for $O_g(1)$
values of $t$.
\end{lemma}
\begin{proof}
The number of roots of $x^2\equiv4g\bmod f^2$ is
$O_g(2^{\omega(f)})$. At a prime not dividing $2g$ use the
simple-root lifting rule. At each fixed prime dividing $2g$, if
the modulus exponent exceeds $v_p(4g)$ then this valuation must
be even. Divide out the corresponding square. The unit equation
has at most four roots at any prime power, and the lifting loss
is bounded in terms of $g$. Smaller exponents are bounded as well.
For $F<f\le T^{2/3}$ sum $O_g(2^{\omega(f)}(1+T/f^2))$
and use $2^{\omega(f)}\le\tau(f)$ and the elementary divisor sum.

For a fixed $\Delta_t$ all $\gamma_t$ generate integral ideals
of norm $|g|$ in the same field. There are at most $\tau(|g|)$
such ideals by prime ideal factorization. Generators for any one of
them differ by units. Since $\gamma_t\asymp_g T$ and the regulator
of every real quadratic field is bounded below by an absolute
positive constant, there are $O_g(1)$ possible generators in this
dyadic range. This proves the stated multiplicity bound. If $f_t>T^{2/3}$ then $\Delta_t\ll_g T^{2/3}$.
Summing the multiplicity estimate concludes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{norm-thm:main}]
Use Lemma~\ref{norm-lem:conductor} at $F=L^{A+3}$ and discard
$O_{g,A}(T/L^A)$ parameters. Since $f_t\OO_{K_t}\subseteq\OO_t$,
an $\alpha$ from \eqref{norm-eq:main} gives an element $f_t\alpha$ in
the order with norm bounded by $Y=L^{2A+6+B}$ in absolute value
and with unchanged logarithmic coordinate. Take
$K=c\sqrt{L\log\log L}/\log L$ with $c>0$ sufficiently small
in Theorem~\ref{norm-thm:order}. Then
$\mathcal H(K)=c^{-2}\log L$ and $K L^2=c\mathcal R(T)$.
All conditions hold and the exceptional count is $O_g(T/L^A)$.
Dividing by $f_t$ preserves membership of
$\Q^\times\gamma_t^\Z$.

The ideals of $\gamma_t$ and $\bar\gamma_t$ in the maximal order
are coprime because their sum is $t$ and their product is $g$
as elements. Each ideal has norm $|g|>1$.
A unit $q\gamma_t^v$ with $q\in\Q^\times$ would give
$(\gamma_t)^v=(\bar\gamma_t)^v$ by conjugation, hence $v=0$,
leaving only the units $\pm1$. A fundamental unit has
$|u|=R(K_t)$ and cannot occur in \eqref{norm-eq:main}. This proves
the regulator assertion.
\end{proof}

\begin{lemma}\label{norm-lem:moment}
For every fixed real $k>0$, with the Kronecker character
$\chi_\Delta(n)=(\Delta/n)$,
\[
 \sum_{T<t\le2T}
   \left(\frac{L(1,\chi_{\Delta_t})}{f_t}\right)^k\ll_{g,k} T.
\]
\end{lemma}
\begin{proof}
Put $z=(\log(10T^2))^4$. By \cite[Proposition 3.2]{Lam} and
Lemma~\ref{norm-lem:conductor}, apart from $O_g(T^{1/2+o(1)})$
parameters we have
\[
 \frac{L(1,\chi_{\Delta_t})}{f_t}
 \ll \prod_{p\le z}(1-\chi_{D_t}(p)/p)^{-1}.
\]
Indeed the characters agree at $p\nmid f_t$ and each missing factor
at $p\mid f_t$ is at most $p/(p-1)\le p$, with product at most
$f_t$. For the exceptional parameters use
$L(1,\chi_{\Delta_t})\ll\log T$ by periodicity.

By taking logarithms and bounding the terms of order at least two
absolutely, it remains to bound the mean of $\exp(kS(t))$, where
\[
 S(t)=\sum_{\substack{p\le z\\p\nmid2g}}
   \frac1p \leg{t^2-4g}{p}.
\]
Discarding the fixed primes dividing $2g$ only changes a constant.
In the model with independent uniform residues modulo the primes,
each sign has mean $-1/p$, by counting factorizations of $4g$
over $\mathbb F_p$. Thus the model expectation of $\exp(k S)$ is
bounded by $\prod_p(1+O_k(p^{-2}))\ll_k1$.
To pass to the integer average, truncate the exponential series
at $J=\lceil(\log L)^2\rceil$. In both models
$|kS|\ll_k1+\log\log L$ by Mertens' theorem, so the tail is $o(1)$
uniformly by the exponential series remainder. Every monomial up to
degree $J$ has period at most $z^J=T^{o(1)}$ and its complete
average is the independent model average. The sum of absolute
coefficients after expansion is at most
$\exp(k\sum_{p\le z}1/p)=T^{o(1)}$. The error in the mean is
therefore $O(T^{-1+o(1)})$ for the truncated series. This proves
the lemma.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{norm-cor:avg}]
Dirichlet's class number formula gives
\[
 h(K_t)=\frac{\sqrt{D_t}}{2R(K_t)}
                 \frac{L(1,\chi_{\Delta_t})}{f_t}.
\]
Apply Theorem~\ref{norm-thm:main} with $A>4k+2$, $B=1$, and use
Lemma~\ref{norm-lem:moment}. The contribution of the exceptional
parameters is $O_{g,k}(T^{1+k} L^{k-A})$, using
$h(K_t)\ll_g T L$ from the same formula and the uniform positive
lower bound on the regulator. This is smaller than the claimed
bound. The remaining parameters contribute
$O_{g,k}(T(T/\mathcal R(T))^k)$.
\end{proof}

\section{The stronger bound for nonsquare norms}\label{norm-sec:squares}

Take $g=\nu^2$ and $\N\alpha$ nonsquare. Apply
Lemmas~\ref{norm-lem:reduce}--\ref{norm-lem:aux} with this value of $g$.
In \eqref{norm-eq:quad} the integer $C=m\nu^{2j}/c^2$ is nonsquare.
The following argument counts the parameters on each auxiliary
curve without introducing the prime factors of a resultant.

\begin{lemma}\label{norm-lem:specialize}
In \eqref{norm-eq:curve} put
\[
 P(t)=G(t)^2-t F(t)G(t)+g F(t)^2,\qquad W(t)=C P(t).
\]
Then $W$ is nonzero and is not a square in $\Q[t]$.
For primitive solutions of \eqref{norm-eq:quad} on this curve,
$W(t)$ is an integer square. At most $d$ values of $t$ give zero
at such solutions.
\end{lemma}
\begin{proof}
First cancel any common polynomial factor of $F,G$ over $\Q$.
This removes a square factor from $W$ and can be done for the
nonsquareness argument alone. For the resulting coprime pair,
at $2\nu$ we have
\[
 P(2\nu)=(G(2\nu)-\nu F(2\nu))^2 .
\]
If this is nonzero, $W(2\nu)$ is nonsquare since $C$ is nonsquare.
Otherwise $G(2\nu)=\nu F(2\nu)\ne0$ and
\[
 P(t)=(G(t)-\nu F(t))^2-(t-2\nu)F(t)G(t)
\]
has a simple zero at $2\nu$. This also proves nonvanishing and
nonsquareness. Put back the canceled factor.

For a solution, $\gcd(a,b)=1$ and \eqref{norm-eq:curve} imply
$(F(t),G(t))=w(b,-a)$ for some integer $w$.
Consequently $P(t)=Cw^2$ and $W(t)=(Cw)^2$. With $C\ne0$ this
is zero only at a common zero of $F,G$, of which there are at most
$d$.
\end{proof}

Here is a version of the square sieve with enough uniformity for
growing degrees. Heights in this lemma are logarithmic. We write
$\htp(V)=\log\max(2,\max_i |v_i|)$ for $V(x)=\sum_i v_i x^i$.

\begin{lemma}\label{norm-lem:squaresieve}
Suppose $U\ge L^{60}$, $U\le T$, and $V\in\Z[x]$ is a nonzero
polynomial of degree $O_g(L)$ and height $O_g(L^4)$. If $V$ is
not a square in $\Q[x]$, the number of integers $u$ in an interval
of length at most $U$, with $|u|\le3U$, for which $V(u)$ is a
nonzero integer square is
\[
 \ll_g L^3 U^{2/3}.
\]
The constants can depend on the constants in the degree and
height bounds.
\end{lemma}
\begin{proof}
If every irreducible factor over $\Q$ has even multiplicity, $V$
is a rational nonsquare constant times a square in $\Q[x]$ and
there are no such values. Otherwise write
$V=b V_0 V_1^2$, with $b$ a nonzero integer, $V_0,V_1$ primitive
integral polynomials and $V_0$ nonconstant and squarefree over $\Q$.
The content can absorb a sign. Write $D_0=\deg V=O_g(L)$.
The height bounds imply
\[
 \log\bigl(2|b\,\operatorname{lc}(V_0)\disc(V_0)|\bigr)
 \ll_g L^7.
\]
Indeed the leading coefficients of the factors divide that of $V$,
and the absolute values of all roots are at most $1+\exp(\htp(V))$.
The product formula for the discriminant gives the displayed
bound. We use discriminant one in degree one.

Let $P=U^{1/3}$. In $(P,2P]$ discard $2$ and the primes dividing
$b\,\operatorname{lc}(V_0)\disc(V_0)$. By the prime number theorem
the remaining set $\mathcal S$ has size $J\gg P/\log P$.
For $\ell\in\mathcal S$, the Weil estimate for the quadratic
character sum of $V_0$ and omission of the zeros of $V_1$ give
\[
 \left|\sum_{u\bmod\ell}\leg{V(u)}{\ell}\right|
 \ll D_0\sqrt\ell .
\]
For any $u$ in the interval with $V(u)\ne0$,
$\log|V(u)|\ll_g L^4$. Thus for a nonzero square value,
at least $J/2$ of these primes do not divide it, and every such
prime contributes one to its character sum. For large $L$ this
follows from $P\ge L^{20}$. The count of square values is bounded by
\[
 \frac{4}{J^2}\sum_u
   \left(\sum_{\ell\in\mathcal S}\leg{V(u)}{\ell}\right)^2 .
\]
The diagonal contributes $O(U/J)$. For two distinct primes $\ell,r$
the complete sum modulo $\ell r$ is $O(D_0^2 P)$ by the Chinese
remainder theorem. Splitting into complete periods and a remainder,
the sum on the interval is $O(D_0^2 U/P+P^2)$ in absolute value.
The asserted estimate follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{norm-thm:norm}]
Put $D_*=8C_*^2+1$, so $d\le D_* K^2$ in \eqref{norm-eq:choices}.
Choose $c_0>0$ sufficiently small that $c_0\le1$ and
$1/(4D_*c_0^2)\ge 1000$. Then
\begin{equation}\label{norm-eq:U}
 \log U\ge L/(4d)\ge L/(4D_*K^2)\ge1000\log L .
\end{equation}
We may take $c_1=1/(100D_*)$. In particular $\log Y\le L/16$
and $Y\le U^{1/25}$.

For each nonempty choice of $m,j,c$, residue class and dyadic part
in Lemma~\ref{norm-lem:aux}, apply Lemma~\ref{norm-lem:specialize} to its
equation. Choose $0\le t_0<M$ for the residue class and put
$V(u)=W(t_0+Mu)$. The substitution is invertible over $\Q$ and
preserves nonsquareness. Its degree is at most $2d+1$, and
$\htp(V)\ll_g L^4$ by the height in Lemma~\ref{norm-lem:aux},
$|C|\le YH$ and $M\le T$. Our $u$ lie in an interval of length
$U$ with $|u|\le3U$. By Lemma~\ref{norm-lem:squaresieve}, adding back
the common zeros, we obtain $O_g(L^3 U^{2/3})$ parameters in
this part.

There are at most $2Y$ choices for $m$, at most $Y$ for $c$,
$O(KL)$ choices for $j$, at most $M$ residue classes and at
most $O_g((KL)^2)$ curves for each of them. Consequently the count
is
\[
 \ll_g Y^2 L^9 M U^{2/3}
   =Y^2 L^9 T U^{-1/3}
   \ll_g T U^{-1/5}\ll_g T\exp(-c_1 L/K^2),
\]
using \eqref{norm-eq:U}. This proves \eqref{norm-eq:count}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{norm-cor:odd}]
In the maximal order $\OO_t$ the ideal $J=(\nu,\gamma_t)$
has norm $\nu$, by reduction of the constant coefficient
modulo $\nu$. Moreover
\[
 J^2=(\nu^2,\nu\gamma_t,t\gamma_t-\nu^2)=(\gamma_t)
\]
by $(t,\nu)=1$ and $\nu^2=\gamma_t\bar\gamma_t$.
Thus odd class number makes $J$ principal. A generator has
norm $\pm\nu$, nonsquare by the hypothesis. Apply
Corollary~\ref{norm-cor:polylog} with $B=1$ and use $\log D_t=2L+O(1)$.
\end{proof}

\begin{remark}
The nonsquare-norm exclusion in Corollary~\ref{norm-cor:polylog}
also holds in $\OO_{K_t}$ outside $O_{g,A,B}(T/L^A)$ parameters.
Indeed Lemma~\ref{norm-lem:conductor} permits us to take $f_t\le L^{A+3}$.
Multiplication by $f_t$ preserves the logarithmic coordinate and the
norm square class, and increases the norm bound to $L^{B+2A+6}$.
Apply the corollary in $\OO_t$ with this enlarged exponent.
This observation by itself does not supply a nonsquare norm.
\end{remark}

\section{Limits of the estimates}

The argument at $2\nu$ requires $C$ to be nonsquare, so it does not
directly control a norm-one unit. The prime-support argument applies
to norm one but loses an iterated logarithm. Both estimates use
$d\asymp K^2$ and a final interval of length about
$\exp(L/(4d))$ in the progression parameter. Their savings vanish
when this interval remains bounded.

The excluded cases $g=\pm1$ already have a unit $\gamma_t$ with
logarithm of order $\log T$, so the conclusion on regulators could
not hold uniformly in those cases. Nor can one drop $(t,g)=1$
without further conditions. For example if $g=a^2$ with $a\ge2$
and $a\mid t$, then $\gamma_t/a$ is a unit of the maximal order.

The estimate \eqref{norm-eq:avg} still permits all these fields to have
class number larger than one. Its proof gives no lower bound for
the proportion of class number one.

\part{Primes in bounded intervals}
\section{Two bounds for prime clusters}\label{cluster-sec:cluster}
For primes $p,q$ with $8\mid(p-q)$, put $\nu=|p-q|/4$ as in
Section~1. The corresponding fixed norm in Part I is $g=\nu^2$.

For a positive fundamental discriminant $D>1$ write
\[
 K_D=\Q(\sqrt D),\quad h_D=|\Cl(K_D)|,\quad
 R_D=\log\epsilon_D,\quad \chi_D(n)=(D/n).
\]
Here $\epsilon_D>1$ generates the units modulo signs, the symbol
is Kronecker's, and the class group is ordinary. We use the formula
\[
  2h_DR_D=\sqrt D\,L(1,\chi_D).
\]

\begin{theorem}\label{cluster-th:main}
Let $s\ge1$ be an integer and $0<\eps<1$. There are positive
constants $C,H,c$ depending only on $s,\eps$ with the following
property. For large $N$ and any $y=y(N)\to\infty$ with
$y\le c\log N$, at least
\begin{equation}\label{cluster-eq:count}
 \frac{N}{(\log N)^C}\exp(-C\pi(y))
\end{equation}
pairwise disjoint intervals $[n,n+H]$, $N<n\le2N$, each contain
two disjoint sets $\calP,\calQ$ of $s$ primes congruent to $3\bmod4$.
For every $p\in\calP$, $q\in\calQ$ we have $8\mid(p-q)$, and
$D=pq$ is fundamental with
\begin{align}
 h_D&\equiv1\pmod2,&
 R_D&\ge\frac{(\log D-2\log 2)^2}{4\log(|p-q|/4)},\label{cluster-eq:R}\\
 L(1,\chi_D)&\ll_{s,\eps}(\log y)^{-1+\eps},&
 h_D&\ll_{s,\eps}
 \frac{\sqrt D}{(\log D)^2(\log y)^{1-\eps}}.\label{cluster-eq:h}
\end{align}
The primes can also be required to be congruent to one another
modulo every member of a prescribed finite set of primes.
In that case the constants may also depend on the set.
\end{theorem}

Two choices of $y$ give useful ranges for the family size and the
class-number bound. Taking $N=\lfloor\sqrt X/3\rfloor$ and
$y=c\log N$ gives at least $X^{1/2-o(1)}$ distinct discriminants
$D\le X$ with
$h_D\ll_{s,\eps}\sqrt D/((\log D)^2(\log_2 D)^{1-\eps})$.
Taking $y=(\log_2 N)\log_3 N$ gives at least
$\sqrt X/(\log X)^{O_{s,\eps}(1)}$ fields, with
$(\log_3 D)^{1-\eps}$ in place of the second-log factor in the
denominator. In both ranges, $D\asymp X$. Moreover, every prime
specified in the final assertion of the theorem splits in each field,
since $D$ is a nonzero square modulo that prime and $D\equiv1\pmod8$.

\begin{corollary}\label{cluster-cor:fixed}
For any $s,\eps$ as above there are fixed distinct integers
$a_1,\ldots,a_s,b_1,\ldots,b_s$ such that for infinitely many
positive integers $n$, all the $n+a_i,n+b_j$ are primes as in
Theorem~\ref{cluster-th:main}. For all $s^2$ products $D_{ij}=(n+a_i)(n+b_j)$
simultaneously,
\[
 L(1,\chi_{D_{ij}})
   \sim C_{ij}(\log\log D_{ij})^{-\gamma_{ij}},
 \qquad 1-\eps\le\gamma_{ij}\le1,\quad C_{ij}>0 .
\]
The constants and exponents are independent of $n$ along this
sequence. In particular a single fixed gap works for $s=1$.
\end{corollary}

For the second choice of $y$ the exceptional set in
Corollary~\ref{norm-cor:odd} can be made smaller than the number
of disjoint clusters. We give a dyadic form of the conclusion.

\begin{corollary}\label{cluster-cor:cluster}
Let $s\ge1$ be a fixed integer and $0<\eps<1$. There are constants
$C,H>0$ depending only on $s,\eps$. For every sufficiently large $X$,
there are at least $\sqrt X/(\log X)^C$ disjoint intervals of length
$H$ containing two disjoint sets $\calP,\calQ$ of $s$ primes
congruent to $3\bmod4$. For \emph{every} $p\in\calP$, $q\in\calQ$
in one interval, $D=pq\in(X,2X]$ is fundamental, $h_D$ is odd,
and
\begin{equation}\label{cluster-eq:sharp}
 R_D\gg_{s,\eps}\frac{(\log D)^{5/2}}{\sqrt{\log_2 D}},\qquad
 h_D\ll_{s,\eps}
 \frac{\sqrt D\,\sqrt{\log_2 D}}
 {(\log D)^{5/2}(\log_3 D)^{1-\eps}}.
\end{equation}
All these $D$ are different.
\end{corollary}

Bernardini \cite[Theorems 1.1--1.2]{Ber} obtains
$h_D\ll\sqrt D/((\log D)^2\log_2 D)$ for at least $X^{1/2-\delta}$
fundamental discriminants below $X$ for each fixed $\delta>0$,
and gives simultaneous bounds for several discriminants.
Corollary~\ref{cluster-cor:cluster} concerns products of nearby primes
with odd class number. The larger regulator in \eqref{cluster-eq:sharp}
more than compensates for the weaker saving in $L(1,\chi_D)$.

The partitioned sieve of Banks, Freiberg and Maynard
\cite[Section 4]{BFM} supplies primes in many blocks of shifts.
We label the blocks by sign vectors. If the normalized inner products
of all pairs of $k$ such vectors are at most $-\rho$, squaring the
length of their sum gives $\rho\le1/(k-1)$. We only need two nearly
opposite labels, each represented by at least $s$ occupied blocks.
This gives simultaneous control of all $s^2$ Euler products.

\section{A partitioned prime cluster estimate}

We need a quantitative version of the partition argument in
\cite[Section 4]{BFM}. We give the details to track the lift from
$W$ to $2W$ and the uniformity in the initial residue class.

\begin{lemma}\label{cluster-lem:cluster}
Let $M$ be a sufficiently large fixed integer. For some sufficiently
large multiple $k$ of $M$, take fixed distinct nonnegative shifts
$h_1,\ldots,h_k$, forming an admissible tuple, and partition the
indices into $M$ equal blocks. Let $w=c\log N$, for a sufficiently
small fixed $c>0$. For each large $N$ one may omit at most one prime
$Z$, with $Z\to\infty$ whenever present, and put
\[
 W=\prod_{\substack{\ell\le w\\ \ell\ne Z}}\ell,\qquad Q=2W,
 \qquad B=\frac{\varphi(W)}{W}\log N .
\]
Here and below $\ell$ in prime products denotes a rational prime.
For every $b\bmod Q$ with $(\prod_i(b+h_i),Q)=1$, at least
\[
 \frac{N}{Q(\log N)^{C_k}}
\]
integers $N<n\le2N$, $n\equiv b\bmod Q$, have a prime $n+h_i$
in more than $M/32$ distinct blocks. The constants may depend
on the fixed shifts. The same $Z$ works for all $b$.
\end{lemma}

\begin{proof}
We spell out the estimates of \cite[Lemmas 4.4--4.6]{BFM}
that we use. Choose a small support parameter $\delta>0$,
take $k$ sufficiently large, and choose the sieve test function
$F$ on the simplex $\sum t_i\le\delta$, $t_i\ge0$.
With the integrals of \cite[Lemma 4.5]{BFM} write
\[
 I=\int F^2,\qquad J=\int\left(\int F\,dt_k\right)^2,\qquad
 U=\int\left(\iint F\,dt_{k-1}dt_k\right)^2,
\]
integrating the other variables in the outer integrals. We use
a symmetric $F$ with $I>0$. Put $a=M/4$. Scaling the usual
simplex test function to support size $a/\log k<\delta$ gives
\begin{equation}\label{cluster-eq:IJU}
 kJ/I\ge0.98a,\qquad k^2U/I\le1.02a^2 .
\end{equation}
Indeed the unscaled test function in the proof of
\cite[Lemma 4.6]{BFM} has ratios at least
$(1-o(1))\log k$ and at most $(1+o(1))(\log k)^2$, respectively.
A dilation by $a/\log k$ multiplies the ratios by $a/\log k$
and $(a/\log k)^2$. Smooth product approximations with support
in the larger simplex preserve the two strict margins. Equivalently
one can fix $\rho=1/2$ in that lemma and take
$\delta=2a/\log k$.

For the weights $v_n$ given by the square of the divisor sum
in \cite[(4.22) and Lemma 4.5]{BFM}, over this residue class put
$T=NB^{-k}I/Q$. Their three estimates are
\begin{align}
 \sum_n v_n&=(1+o(1))T,\label{cluster-eq:sieve0}\\
 \sum_n v_n\one_{\calP_0}(n+h_i)&=(1+o(1))T\,J/I,\label{cluster-eq:sieve1}\\
 \sum_n v_n\one_{\calP_0}(n+h_i)\one_{\calP_0}(n+h_j)
    &\le(4+O(\delta)+o(1))T\,U/I\quad(i\ne j),\label{cluster-eq:sieve2}
\end{align}
where $\calP_0$ denotes the set of all rational primes.
Choose $\delta$ so small that the constant in the last estimate
is at most $4.2$ for large $N$. This is the elementary Selberg
upper bound used there. In the auxiliary one-dimensional Selberg
weight use $G(\log e/\log N)$ with $G(0)=1$, supported on
$[0,1/4-2\delta]$. Smooth approximation to the linear taper gives
$\int_0^\infty (G')^2\le (1/4-2\delta)^{-1}+\delta$.
We may restrict $e$ to be coprime to $Z$. On a prime larger than
$N^{1/4-2\delta}$ the divisor sum is still one.
This keeps the possible exceptional factor
out of every use of the distribution theorem.

Here are details for passing from $W$ to $Q$.
The omitted prime can be taken from \cite[Lemma 4.1]{BFM} with
$T_*=(3N)^{4c}$ and $P_*=T_*^{1/\log_2 T_*}$, using its full
zero-free constant. For each endpoint $x\in[N/2,3N]$ apply
\cite[Theorem 4.2]{BFM} with parameter $2c$ and a quarter of
that constant. The conductor and smoothness bounds at
$x^{4c}$ are contained in the bounds at $T_*$, and the ratios
of the corresponding $\log P$ tend to one uniformly. Any
exceptional character for the narrower region has a real zero,
hence is the same character as at $T_*$ by uniqueness. If the
latter does not exist no prime is omitted. Otherwise its largest
prime factor $Z$ tends to infinity by \cite[(4.7)]{BFM}.
In particular the fixed differences of shifts have all their
prime divisors in $W$ for large $N$.

In that distribution theorem the required squarefree common
divisor is $q_0=W$, which satisfies $W=N^{c+o(1)}<x^{2c}$ and
$P^+(W)\le c\log N<x^{2c/\log_2 x}$. The moduli summed over
are arbitrary multiples of $q_0$ coprime to the exceptional
prime, and in particular include the moduli $Qr$ used here.
Choose $c$ sufficiently small in terms of $k,\delta$ and the
required logarithmic saving. The moduli in the pair bound are
at most $Q N^{1/2-2\delta}$ using the auxiliary support
$1/4-2\delta$, so there is room to use the level $1/2-\delta$.
The other two estimates need only smaller moduli.
The theorem with the maximum over reduced residue classes
gives the same errors for this subcollection of moduli.
The prime number theorem and
$\sum_{r\le N}1/\varphi(Qr)\ll(\log N)/\varphi(Q)$ allow one
to replace the numerator $\psi(x)$ by $x$ in the main terms.
Partial summation over $x$ and removal of prime powers give
the prime interval estimates uniformly for the fixed shifts.
Inside the partial summation integral, sum absolute errors
over moduli at each $x$ before integrating.
The cost of removing prime powers, summed over the moduli,
is $O(N^{1-\delta+o(1)}/W)$ with this level, and the
Cauchy--Schwarz argument of \cite[Lemma 4.5]{BFM} absorbs
the fixed divisor weights by choosing the logarithmic saving
large enough.

On the main-term side, the prime divisors of $Q$ and $W$
are identical and $\varphi(Q)/Q=\varphi(W)/W$. The divisor
variables and their coprimality conditions in
\cite[Lemma 4.4]{BFM} are unchanged. The initial counts
$N/W$ and the prime main terms involving $1/\varphi(W)$
both acquire the same factor $1/2$. This proves
\eqref{cluster-eq:sieve0}--\eqref{cluster-eq:sieve2} with the stated normalization.
All estimates are uniform in the allowed $b$.

Let $z_j(n)$ count the primes in block $j$ and set
\[
 V(n)=\sum_{j=1}^M\left(z_j(n)-\binom{z_j(n)}2\right).
\]
Each summand is at most the indicator that the block is occupied.
By \eqref{cluster-eq:IJU}--\eqref{cluster-eq:sieve2},
\[
 \frac{\sum_n v_nV(n)}{T}
 \ge (0.98-o(1))a-4.2\cdot 1.02\,\frac{a^2}{2M}
 > M/10 .
\]
Since $V(n)\le M$, the total weight of integers occupying more
than $M/32$ blocks is $\gg T$.

For clarity we remove the weights with a logarithmic loss.
The coefficients in \cite[(4.22)]{BFM} are bounded for fixed
$k,F$. Thus $v_n^2\ll\prod_i \tau(n+h_i)^4$.
For every fixed $A>0$ and fixed shift $h_i$ we have
\begin{equation}\label{cluster-eq:divisor}
 \sum_{\substack{N<n\le2N\\n\equiv b\bmod Q}}
     \tau(n+h_i)^A\ll_A (N/Q)(\log N)^{O_A(1)}.
\end{equation}
To see this, any integer $m\le3N$ satisfies
$\tau(m)^A\ll_A\sum_{d\mid m,\,d\le N^{1/4}}\tau(d)^{C_A}$.
There are at most five prime factors with multiplicity above
$N^{1/4}$, and the others can be partitioned into a bounded
number of products $\le N^{1/4}$ by minimizing the number of
parts. Two parts then have product $>N^{1/4}$ and pairing
parts gives the bound on their number. Use the largest divisor
count of any part and submultiplicativity. In the application
$(d,Q)=1$ and each $d$ costs at most $N/(Qd)+1\ll N/(Qd)$.
The elementary harmonic divisor moment bound proves
\eqref{cluster-eq:divisor}. H\"older now gives
$\sum_n v_n^2\ll(N/Q)(\log N)^{O_k(1)}$.
Since $B\le\log N$, Cauchy--Schwarz gives the required
unweighted lower bound.
\end{proof}

\section{Prescribing quadratic symbols on a prime tuple}

\begin{lemma}\label{cluster-lem:cube}
If $\mathcal A\subseteq\{-1,1\}^d$ has density at least
$\sigma>0$, there are $u,v\in\mathcal A$ with
\[
 \#\{j:u_j=v_j\}\le\sqrt{2d\log(1/\sigma)}.
\]
In particular for every fixed $\eps>0$ and sufficiently large
$d=d(\eps,\sigma)$ the two vertices can be chosen distinct with
$d^{-1}\sum_j u_jv_j\le-1+\eps$.
\end{lemma}
\begin{proof}
Let $f(x)$ be the Hamming distance from $x$ to $\mathcal A$
and $a=\mathbb E f$ on the uniform cube. Flipping a coordinate changes
$f$ by at most one. The two one-sided bounded differences
inequalities \cite{McD} both have tail bound $\exp(-2t^2/d)$
at distance $t$ from the mean. Since $\PP(f=0)\ge\sigma$,
$a\le\sqrt{d\log(1/\sigma)/2}$. The least value of $f$ on
$-\mathcal A$ is at most $a+\sqrt{d\log(1/\sigma)/2}$ by
the upper tail and $\PP(-\mathcal A)\ge\sigma$.
The distance from $-v$ to $u$ counts their agreements before
negating $v$. This proves the claim.
\end{proof}

Fix $d$ so large that the last conclusion holds for
$\sigma=1/64$ and that $M=64s\,2^d$ is large enough for
Lemma~\ref{cluster-lem:cluster}. Assign $64s$ blocks to each cube
vertex, labeling each shift by its block's vertex $u(i)$.
If more than $M/32$ blocks are occupied, more than $2^d/64$
labels have at least $s$ occupied blocks each. Otherwise the
number of occupied blocks is at most
\[
 (2^d/64)\,64s+2^d(s-1)<M/32.
\]
Apply Lemma~\ref{cluster-lem:cube} to these labels. From each of the
two resulting labels take one prime in each of $s$ occupied
blocks. Then every cross pair of shift indices satisfies
\begin{equation}\label{cluster-eq:gamma}
 \gamma_{ij}:=-d^{-1}\sum_{r=1}^d u(i)_r u(j)_r\ge1-\eps.
\end{equation}
This selection is made after the prime test.

To implement the labels arithmetically, take
\[
 h_i=iH_0 \quad (1\le i\le k),\qquad
 H_0=8\prod_{3\le\ell\le k}\ell
\]
and multiply $H_0$ by any additional fixed primes requested
in Theorem~\ref{cluster-th:main}. Write $H=h_k$. The shifts are
admissible, since they are all zero modulo every prime $\le k$
and there are only $k$ shifts at larger primes.
Choose a fixed $H_1>H$ large enough for the following fact.
For every prime $\ell>H_1$ and every sign pattern
$\xi\in\{-1,1\}^k$, at least $2^{-k-1}\ell$ values of
$b\bmod\ell$ satisfy
\[
 \leg{b+h_i}{\ell}=\xi_i\quad(1\le i\le k).
\]
Indeed expand $2^{-k}\prod_i(1+\xi_i\leg{b+h_i}{\ell})$,
remove at most $k$ zeros, and use the Weil bound for each
nonempty subproduct. The roots are distinct, giving a total
$\ell/2^k+O_k(\sqrt\ell)$.

List the primes greater than $H_1$ in increasing order, assigning
them coordinates $r(\ell)=1,2,\ldots,d,1,2,\ldots$ cyclically,
independently of $N$ and of any omitted prime.
Use $W,Q,Z$ from Lemma~\ref{cluster-lem:cluster}, with $w=c\log N$.
Consider all classes $b\bmod Q$ satisfying
\begin{enumerate}
\item $b=3\bmod4$ and at each odd prime $\ell\le H_1$ a fixed
residue avoiding all $-h_i$,
\item at $H_1<\ell\le y$ with $\ell\ne Z$,
$\leg{b+h_i}{\ell}=u(i)_{r(\ell)}$ for every $i$,
\item at $y<\ell\le w$ with $\ell\ne Z$, any residue avoiding
all $-h_i$.
\end{enumerate}
We take $N$ large enough that $y>H_1$ and $Z>H_1$ when present.
For the resulting set $\calB$ the Chinese remainder theorem gives
\begin{equation}\label{cluster-eq:residues}
 |\calB|\gg Q\exp(-C_k\pi(y))(\log N)^{-C_k}.
\end{equation}
In fact each prime in the second condition costs at most a
factor $2^{k+1}$ in density, and for the third condition the
product of the fractions $1-k/\ell$ is $\gg_k(\log w)^{-k}$.
The modulus $Q$ contains precisely the factor $4$ at two.

\section{Completion of the Euler products}

For $i\ne j$ set $f_{ij}(x)=(x+h_i)(x+h_j)$.
For $D=f_{ij}(n)$ a product of two of the selected primes,
those primes are $3\bmod4$ and $D\equiv1\bmod8$.
At every odd prime $\ell$ the symbol is
$\chi_D(\ell)=\leg{f_{ij}(n)}{\ell}$, including the value zero.
Put $\zeta_{ij}(2)=1$ and take $\zeta_{ij}(\ell)$ to be the
prescribed value at $\ell\le H_1$ and
$u(i)_{r(\ell)}u(j)_{r(\ell)}$ for $\ell>H_1$. Then
\begin{equation}\label{cluster-eq:front}
 \prod_{\ell\le y}(1-\chi_D(\ell)/\ell)^{-1}
   =(C_{ij}+o(1))(\log y)^{-\gamma_{ij}}
\end{equation}
with $C_{ij}>0$ independent of $N$. Indeed, replacing the
possible omitted factor by the prescribed one costs $1+o(1)$
since $Z\to\infty$. The sequence of
$\zeta_{ij}(\ell)+\gamma_{ij}$ on successive primes above
$H_1$ is periodic with mean zero. Its sum with weights $1/\ell$
converges by partial summation. Use Mertens' theorem for the
constant part and absolute convergence for higher powers.
This proves \eqref{cluster-eq:front} and defines the constants.
All errors are uniform over the fixed finite collection of pairs.

\begin{lemma}\label{cluster-lem:tail}
Apart from $o(|\calB|)$ classes $b\in\calB$ and then at most
$O_A(N/(Q(\log N)^A))$ integers $N<n\le2N$ in each remaining
class, we have simultaneously for all $i\ne j$
\begin{equation}\label{cluster-eq:tail}
 \sum_{y<\ell\le (\log(10N^2))^4}\frac1\ell
             \leg{f_{ij}(n)}{\ell}=o(1).
\end{equation}
Here $A>0$ is any fixed number.
\end{lemma}
\begin{proof}
First take $y<\ell\le w$, excluding $Z$. Under the uniform
distribution on $\calB$ the residue choices at these primes
are independent. The complete character sum of $f_{ij}$ is
$-1$, since it is a monic quadratic with distinct roots modulo
$\ell$. Removing the $k$ forbidden residues gives a mean
$O_k(1/\ell)$ for the sign. The mean of the weighted sum is
$O_k(1/y)$ and its variance is $O(1/y)$. Chebyshev's inequality
discards $o(|\calB|)$ classes so that these sums are
$O_k(y^{-1/4})$ for every pair. If $Z$ falls in this range
its contribution is at most $1/y$.

For the remaining range write $z=(\log(10N^2))^4$.
Fix any $b$. In the $2t$-th moment of
\[
 S(n)=\sum_{w<\ell\le z}\ell^{-1}\leg{f_{ij}(n)}{\ell},
\]
each product depends only on the residue of $n$ modulo the
product $m$ of its distinct primes. We have $(m,Q)=1$ and
$m\le z^{2t}$. Over $n\equiv b\bmod Q$ in our interval its
average differs from the complete mean by $O(mQ/N)$.
Consequently the moment differs from the independent uniform
residue model by
\[
 O_t\left(\frac{Qz^{2t}}{N}
            \left(\sum_{w<\ell\le z}1/\ell\right)^{2t}\right)
 \ll_t N^{-1+c+o(1)}.
\] In that model the mean is $O(1/w)$.
In the centered moment all surviving indices occur at least
twice. A pattern of $j\le t$ distinct primes occurring with
multiplicities $e_i\ge2$ contributes
\[
 \ll_t \prod_{i=1}^j\sum_{\ell>w}\ell^{-e_i}
 \ll_t w^{j-2t}\le w^{-t}.
\]
Thus $\av |S(n)|^{2t}\ll_t w^{-t}$.
Markov at $w^{-1/4}$ with $t>2A$ and a union bound over the
fixed number of pairs prove the assertion.
\end{proof}

\section{Odd class number and a lattice of logarithms}

The order of the following lower bound is classical for a fixed
ideal norm under the hypotheses of Yamamoto and Reiter
\cite{Yamamoto,Reiter}. Bernardini \cite[Theorem 1.3]{Ber} treats
several reduced principal ideals in quadratic orders. The lattice
argument below gives the explicit constant used in
\eqref{cluster-eq:R} and explains the role of oddness when the
given principal ideal has square norm.

\begin{proposition}\label{cluster-prop:pack}
Let $K$ be a real quadratic field of discriminant $D$. Suppose
$J=(\xi)$ is an integral ideal of norm $\nu>1$ with
$(J,\bar J)=1$. Then
\[
 R_D\ge\frac{\big(\log(\sqrt D/2)\big)^2}{\log \nu}.
\]
If a principal integral ideal $I$ of norm $\nu^2$ satisfies
$(I,\bar I)=1$ and the ordinary class number is odd, the same
conclusion holds.
\end{proposition}

\begin{proof}
Set $t=\frac12\log|\xi/\bar\xi|$, $L_0=\log(\sqrt D/2)>0$
and consider the lattice
\[
 \Lambda=\{(j\log \nu/2,jt+mR_D):j,m\in\Z\}.
\]
Its covolume is $(\log \nu)R_D/2$. Each nonzero vector, after
possibly negating it, has $j\ge0$. The algebraic integer
$\beta=\xi^j\epsilon_D^m$ is irrational. For $j>0$ its ideal
differs from its conjugate by coprimality, while for $j=0$
the unit has $m\ne0$. Hence
\[
 \sqrt D\le|\beta-\bar\beta|
 \le 2\nu^{j/2}\exp\bigl(|jt+mR_D|\bigr).
\]
The open diamond $|x|+|y|<L_0$ contains no nonzero lattice
point. Minkowski's convex body theorem gives
$2L_0^2\le4\det\Lambda=2R_D\log \nu$.
For the last assertion, only split primes can divide $I$ and
at most one orientation occurs at each. Since the norm is a
square, $I=J^2$ for an integral ideal $J$ coprime to $\bar J$.
The ordinary ideal class $[J]$ is killed by two, so oddness
makes $J$ principal. Its norm is $\nu$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{cluster-th:main}]
Apply Lemma~\ref{cluster-lem:cluster} to every class retained by
Lemma~\ref{cluster-lem:tail}, choosing $A>C_k+2$. The two lemmas and
\eqref{cluster-eq:residues} give
$\gg N(\log N)^{-C'}\exp(-C'\pi(y))=N^{1-o(1)}$
integers $n$ with the occupied blocks and all tail estimates.
By Lamzouri \cite[Proposition 3.2]{Lam}, apart from at most
$(10N^2)^{1/4+o(1)}=N^{1/2+o(1)}$ positive fundamental
discriminants below $10N^2$,
\[
 L(1,\chi_D)=
 (1+O(1/\log_2 N))
 \prod_{\ell\le(\log(10N^2))^4}(1-\chi_D(\ell)/\ell)^{-1}.
\]
For each fixed pair of shifts $f_{ij}(n)$ is strictly increasing
on this interval. We can therefore discard all integers for
which any prime-pair discriminant is exceptional at a total
cost of $O_k(N^{1/2+o(1)})$. From the remainder greedily choose
pairwise disjoint intervals, losing at most a fixed factor
$2H+1$. This proves the count \eqref{cluster-eq:count} after enlarging $C$.
All cross pairs selected using \eqref{cluster-eq:gamma} now satisfy
\begin{equation}\label{cluster-eq:Lmain}
 L(1,\chi_D)=(C_{ij}+o(1))(\log y)^{-\gamma_{ij}}
\end{equation}
by \eqref{cluster-eq:front}, \eqref{cluster-eq:tail} and
$\sum_{\ell>y}\ell^{-2}=o(1)$.

Take any such $p,q$. By construction $D=pq$ is squarefree,
$D\equiv1\bmod8$, and $p,q\equiv3\bmod4$. Genus theory gives
narrow $2$-rank one. There is no unit of negative norm, since
$x^2-Dz^2=-4$ is impossible modulo $p$. To see why the ordinary
class number is odd, use the ordinary genus character dictionary:
a nontrivial ordinary quadratic character would give a factorization
$D=d_1d_2$ into positive fundamental discriminants $d_i>1$.
The only possible factors $p,q$ fail this condition. Equivalently,
the corresponding unramified quadratic extension of $K_D$ would
be totally real and biquadratic over $\Q$, with the other two
quadratic conductors multiplying to $D$ by the discriminant formula.

Write $\nu=|p-q|/4$. Then $2\le\nu\le H/4$ and $\nu$ is coprime to
$D$ for large $N$. The element
\[
 \gamma=\frac{p+q+2\sqrt D}{4}
\]
has integral trace $(p+q)/2$ and norm $\nu^2$, hence is integral.
A prime ideal dividing it and its conjugate divides both
$\sqrt D$ and $(\nu^2)$, an impossibility. Proposition~\ref{cluster-prop:pack}
gives \eqref{cluster-eq:R}, and \eqref{cluster-eq:Lmain} with the analytic
class number formula proves \eqref{cluster-eq:h}. Distinct intervals
yield disjoint prime sets. Unique factorization makes all the
cross discriminants distinct.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cluster-cor:fixed}]
Take $y=c\log N$ and choose an unbounded sequence of $N$ with
disjoint sampling ranges. Among the finitely many patterns of
chosen shifts at least one recurs infinitely often. Apply
\eqref{cluster-eq:Lmain} to this pattern and use
$\log y/\log_2 D\to1$.
\end{proof}

\section{Regulators on the prime-pair family}

\begin{proof}[Proof of Corollary~\ref{cluster-cor:cluster}]
Repeat the proof of Theorem~\ref{cluster-th:main} with $N=\sqrt X$,
the sampling interval $(N,5N/4]$, and $y=(\log_2 N)\log_3 N$.
The three sieve main terms acquire the same factor $1/4$ and the
tail estimates hold on the shorter interval by restriction. Since $\pi(y)\ll\log_2 N$, we obtain
at least $N/(\log N)^{C'}$ disjoint clusters, for some fixed
$C'=C'(s,\eps)$, with all cross pairs satisfying
\begin{equation}\label{cluster-eq:Eprod}
 D=pq\in(X,2X],\qquad h_D\text{ odd},\qquad
 L(1,\chi_D)\ll_{s,\eps}(\log_3 D)^{-1+\eps}.
\end{equation}
In the construction the shifts are $iH_0$ with $1\le i\le k$ and
$H_0=8\prod_{3\le\ell\le k,\ \ell\ {\rm prime}}\ell$.
Multiply $H_0$ by one additional fixed prime $r>k$ before applying
the sieve. Since $0<|i-j|<r$ for distinct shifts, each possible
$\nu=|p-q|/4$ satisfies $v_r(\nu)=1$ and is therefore nonsquare.
For $t=(p+q)/2$ we have $D=t^2-4\nu^2$ and $N<t\le2N$.
Any common divisor of $t$ and $\nu$ divides both $t-2\nu$ and
$t+2\nu$, which are distinct primes. Hence $(t,\nu)=1$.

For each of the finitely many gaps, apply Corollary~\ref{norm-cor:odd}
with $g=\nu^2$ and $A>C'+2$. Each exceptional $(\nu,t)$ determines
the unordered pair $\{t-2\nu,t+2\nu\}$ and thus eliminates at most
one cluster. The total loss is $O_{s,\eps,A}(N/(\log N)^A)$.
For large $N$ at least half the clusters remain, and every cross
pair satisfies the regulator bound in \eqref{cluster-eq:sharp}.
The identity $2h_D R_D=\sqrt D\,L(1,\chi_D)$ and
\eqref{cluster-eq:Eprod} now give the class-number bound.
Unique factorization gives distinctness. Increasing $C$ absorbs
the fixed factors.
\end{proof}

\begin{remark}
By using an unbounded sequence of disjoint sampling ranges and
pigeonholing the finitely many shift patterns, one obtains infinitely
many translates of one fixed pattern with all these properties.
The bound in \eqref{cluster-eq:sharp} also gives, for every fixed $\delta>0$,
$h_D\ll_{\delta} \sqrt D/(\log D)^{5/2-\delta}$ on an infinite
odd-class-number family.
\end{remark}

\part{Principal splitting on the prime-pair family}
\section{Principal split primes in the same fields}

The next application needs only ordinary class characters.
Appendix~\ref{thin-sec:local} and Appendix~\ref{thin-sec:global}
give the field and family estimates used in the argument.
An exceptional set of size $X^{1-c}$ with unspecified $c>0$ could
contain every cluster. We therefore keep the family size in the
large sieve.

\begin{corollary}\label{cluster-cor:prime}
Assume the estimates \eqref{thin-eq:field},
\eqref{thin-eq:central} and \eqref{thin-eq:global} below.
Fix $\lambda>8/5$. For every sufficiently large $X$
there is a set of $X^{1/2-o(1)}$ odd-class-number discriminants in
$(X,2X]$ as in Theorem~\ref{cluster-th:main}. In each field, if
$P_D,S_D$ count the principal split and all split rational primes
in $(X^\lambda,2X^\lambda]$, then $S_D>0$ and for some $\eta=\eta(\lambda)>0$
\[
 \frac{P_D}{S_D}
   =\frac{1+O_\lambda(X^{-\eta})}{h_D}
   \gg_{\eps,s,\lambda}
      \frac{(\log X)^2(\log_2 X)^{1-\eps}}{\sqrt X}.
\]
All $s^2$ cross products in each of the selected clusters can
satisfy this conclusion simultaneously.
Alternatively one can select
$\gg_{s,\eps}\sqrt X/(\log X)^C$ discriminants as in
Corollary~\ref{cluster-cor:cluster}, with the same relative asymptotic and
\[
 \frac{P_D}{S_D}\gg_{s,\eps,\lambda}
 \frac{(\log X)^{5/2}(\log_3 X)^{1-\eps}}{\sqrt{X\log_2 X}} .
\]
\end{corollary}

\begin{proof}
Set $N=\sqrt X$ and use the interval $(N,5N/4]$ in
Lemma~\ref{cluster-lem:cluster}. The counting and prime main terms acquire
a common factor $1/4$. The distribution estimates apply to these
endpoints and the argument is otherwise unchanged. Every product
lies in $(X,2X]$ for large $X$. Use $y=c\log N$ for the first family and the choice of
Corollary~\ref{cluster-cor:cluster} for the second.

Use the nontrivial ordinary class characters of the fields in the
selected clusters. There are $O_{s,\eps}(\sqrt X)$ fields.
Lemma~\ref{thin-lem:trace} below gives, for both smooth weights,
a sum of absolute normalized prime traces $\ll X^{1/2-c}$ for
some $c>0$. Write $Y=X^\lambda$, $P=\pi(2Y)-\pi(Y)$. By Markov's
inequality we may remove $O(X^{1/2-c/2})$ fields and bound each
of the two sums in any remaining field by $X^{-c/2}$.
The multiplicative large sieve for the primitive $\chi_D$ gives
\[
 \sum_D\left|\sum_{Y<q\le2Y,\ q\ {\rm prime}}\chi_D(q)\right|^2
       \ll (Y+X^2)P.
\]
Since $Y>2X$, at most $O((1+X^{2-\lambda})\log X)$ further fields
have $S_D<P/3$.

For a weight $w$ let $S_D(w),P_D(w)$ be the split and principal split
counts with $w(q/Y)$ in place of the sharp cutoff. Orthogonality in
the ordinary class group gives
\[
 2h_D P_D(w)=2 S_D(w)+P\sum_{\omega\in\mathcal H_D} B(\omega,w).
\]
Indeed the two primes over $q$ are principal simultaneously, and
$\mathcal H_D$ omits the identity. Each $S_D(w)$ differs from $S_D$
by $O(Y X^{-\kappa/2}+1)$ from the boundaries of the interval.
Sandwiching $P_D$ between the two weighted counts and using
$S_D\ge P/3$ now gives the relative error asserted in the corollary.
Each exceptional discriminant discards at most one disjoint
cluster. The lower bound follows from \eqref{cluster-eq:h}.
For the second choice the same power-saving exceptional estimate
is smaller than the number of clusters. Use \eqref{cluster-eq:sharp}
in the last step.
\end{proof}

\section{A finite criterion for class number one}
For these fields $h_D$ is odd, so $h_D=1$ is equivalent to
$R_D>\sqrt D\,L(1,\chi_D)/6$. Even the power $5/2$
in \eqref{cluster-eq:sharp} only gives a logarithmic lower bound for the
regulator. The size of $L(1,\chi_D)$ in \eqref{cluster-eq:Lmain} leaves
a large gap to the required scale.

\subsection{Counting elements of absolute norm three}
We can test for class number one without first computing $R_D$.
Require the primes in Theorem~\ref{cluster-th:main} to be congruent
to one another modulo $3$ and $5$. For the resulting dyadic family
of $\gg\sqrt X/(\log X)^C$ discriminants, put
\[
 b_D=\left\lfloor\frac{\sqrt D}{2}
 \prod_{r\le(\log(2X))^3,\ r\ {\rm prime}}
 (1-\chi_D(r)/r)^{-1}\right\rfloor.
\]

\begin{proposition}\label{cluster-prop:three}
Except for at most $X^{1/3+o(1)}$ discriminants in this family,
\[
 h_D=1\quad\Longleftrightarrow\quad
 \#\{(x,z)\in\Z_{>0}^2:|x^2-Dz^2|=12,\ x<2^{b_D}\}\in\{1,2\}.
\]
\end{proposition}
\begin{proof}
Write $H=\sqrt D\,L(1,\chi_D)=2h_D R_D$. For a solution put
$\beta=(x+z\sqrt D)/2$ and $u=\log(\beta/\sqrt3)$.
Reduction modulo four makes $\beta$ integral. It has absolute norm
three and $u>0$. If neither prime over three is principal there are
no solutions and $h_D>1$.

Otherwise fix a generator $\gamma$ of one of the two primes. Put
$\theta=\frac1{2R_D}\log|\gamma/\bar\gamma|$. This number is
irrational, since a rational value would make a positive power of
$\gamma/\bar\gamma$ a unit although the two prime ideals differ.
The possible $u$ are exactly $R_D|\theta+n|$, $n\in\Z$, each once.
Indeed the generators of one ideal differ by powers of the
fundamental unit and signs. Conjugation chooses the larger absolute
embedding and the sign is fixed by positivity. Thus the number with
$u<H/4$ is $h_D$, and the number with $u<H/2$ is $2h_D$, by counting
integers in intervals of those lengths with nonintegral endpoints.

By \cite[Proposition 3.2]{Lam}, off an exceptional set of size
$X^{1/3+o(1)}$, the Euler product defining $b_D$ approximates
$L(1,\chi_D)$ with relative error $O(1/\log\log X)$. Also
$H\ge2R_D\ge\log D-O(1)$ by the integral basis and the norm of a unit.
Since $1/4<(\log 2)/2<1/2$, for all sufficiently large $X$ we have
$H/4\le(b_D-1)\log 2$ and $b_D\log 2\le H/2$. The formula
$z\sqrt D=\sqrt{x^2\pm12}$ gives $x/2<\exp(u)<x$ for large $D$.
The integer cutoff therefore counts between $h_D$ and $2h_D$
solutions in the principal case. Oddness of $h_D$ proves the claim.
\end{proof}

The exceptional set is negligible relative to
$\sqrt X/(\log X)^C$. This comparison gives no lower bound for the
number of times the test succeeds. Since 5 splits in the chosen
clusters, averages conditioned on inertness at 5 do not apply.

\appendix
\section{Class characters in one field}\label{thin-sec:local}
Here and in the next two appendices the fields have fundamental
discriminants $D\in(X,2X]$ and odd ordinary class number.
Write $L=\log X$, $K_D=\Q(\sqrt D)$ and let $\HHd$ be all nontrivial
characters of $\Cl(K_D)$. We work with $m\ll\sqrt X$ such fields
and write $\HH$ for the disjoint union of the $\HHd$. Implicit
constants can depend on the fixed bound for $m/\sqrt X$. We use
$0<\kappa<1/100$, to be chosen small in terms of $\lambda$.
An exponent $O(\kappa)+o(1)$ allows $C\kappa+\epsilon$ for every
fixed $\epsilon>0$, with $C$ independent of $\kappa$. Norms of
ideals are positive. Write $\chi_d$ for the Kronecker character
of a fundamental discriminant $d$.

Every $\omega\in\HHd$ is a Hecke character unramified at all places.
Conjugation sends it to its inverse, which is different because
$h_D$ is odd. Its degree-two $L$-function has conductor $D$ and
gamma factor $\Gamma_\R(s)^2$ by Hecke theory \cite{Tate}.
In functional equations we write $\pi$ for the induced representation
and $Q_\pi$ for its analytic conductor at height zero, so $Q_\pi\asymp D$.
All finite local parameters have modulus at most one. The class
number formula, $R_D\gg L$ and $L(1,\chi_D)\ll L$ imply
$|\HHd|\ll\sqrt X$ and $|\HH|\ll X$.

\begin{lemma}\label{thin-lem:lattice}
For $N\ge1$ and $|b(\om)|\le1$ supported on integral ideals with
$N\le\Nm\om<2N$,
\begin{equation}\label{thin-eq:field}
 \sum_{\omega\in\HHd}
 \left|\sum_{\om}b(\om)\omega(\om)\right|^2
 \ll L^2(\sqrt X+N)N\log^3(2N).
\end{equation}
Uniformly for $|t|\le X^{2\kappa}$,
\begin{equation}\label{thin-eq:central}
 \sum_{\omega\in\HHd}|L(1/2+it,\omega)|^2
     \ll X^{1/2+O(\kappa)+o(1)}.
\end{equation}
\end{lemma}
\begin{proof}
We first bound the square of the operator norm on primitive ideals
by $O(\sqrt X L+NL)$ for arbitrary coefficients. Put
$t(\gamma)=\frac12\log|\gamma/\bar\gamma|$.
Call an integral ideal primitive if it is not contained in
$(d)$ for any integer $d\ge2$. First restrict the sum to primitive
ideals. Within a class $C$, write $\om=(\gamma)\om_C$. Since
$\gamma\in\om_C^{-1}$, primitivity of $\om$ is exactly primitivity
of $\gamma$ as a vector of this lattice. In a real interval of
length one with center $u$, a representative with $t(\gamma)$ in
that interval gives a primitive vector of length
$\ll\sqrt N D^{-1/4}$ in the unimodular lattice
\[
 D^{-1/4}(\Nm\om_C)^{1/2}
        \operatorname{diag}(\e^{-u},\e^u)
        \{(\beta,\bar\beta):\beta\in\om_C^{-1}\}.
\]
The conventional positive norm of a fractional ideal is used.
A unimodular plane lattice has $O(1+V^2)$ primitive vectors in a
disk of radius $V$. Indeed, for shortest length $\lambda$ the lines
parallel to a shortest vector are spaced $1/\lambda$ apart. The
central line contributes at most two primitive vectors. If a
different line meets the disk, then $V\lambda\ge1$, and the bound
$O(V\lambda(1+V/\lambda))$ suffices since $\lambda\ll1$.
Thus there are $O(1+N/\sqrt X)$ primitive ideals per class per
unit interval, uniformly in the location.

Every such ideal has a representative in a fixed interval of length
$R_D$ by the action of the units. Hence there are
$O((R_D+1)(1+N/\sqrt X))$ per class. Character orthogonality
followed by Cauchy--Schwarz costs at most $h_D$ times this maximum,
which proves the operator bound by $h_DR_D\ll\sqrt X L$.

Every integral ideal is uniquely $(d)$ times a primitive ideal.
The number of integral ideals of norm at most $2N/d^2$ is
$O((N/d^2)\log(2N))$ by the divisor bound for the coefficients
of the Dedekind zeta function. Apply the primitive operator estimate
at scale $N/d^2$ and sum its square roots for $d\le\sqrt{2N}$
using the triangle inequality. The range $N/d^2<1$ contributes
only primitive norm one and satisfies the same bound. This gives
\eqref{thin-eq:field}.

For \eqref{thin-eq:central} use the smooth approximate functional equation
\cite[Theorem 5.3]{IK} with auxiliary factor $\exp(z^2)$.
At $s=1/2+it$ the weight of the term of norm $n$ in the first sum is
\[
 \frac1{2\pi i}\int_{(2)}
   \e^{z^2}\frac{D^{z/2}}{n^z}
   \frac{\Gamma_\R(s+z)^2}{\Gamma_\R(s)^2}\frac{\dd z}{z}.
\]
The dual sum has $1-s$ and the conjugate character with a factor of
modulus one. Stirling's formula on $\Re z=u>0$ bounds the quotient by
$(3+|t|)^u(1+|\Im z|)^{O_u(1)}\exp(O(|\Im z|))$ up to a constant.
Taking $u$ sufficiently large in terms of $\kappa$ truncates at
$X^{1/2+4\kappa}$ with error $O(X^{-10})$. Move to $u=\kappa$
in the finite sum and apply \eqref{thin-eq:field} on each dyadic block
after division by $N^{1+2\kappa}$. The triangle inequality over the
blocks and the absolutely convergent integral gives the result.
\end{proof}
\section{A large sieve across fields}\label{thin-sec:global}

Write $a_\omega(n)=\sum_{\Nm\om=n}\omega(\om)$ and let
$\mu_\omega(n)$ be the coefficient of $n^{-s}$ in
$1/L(s,\omega)$. We use a positive semidefinite majorant as in
\cite[Section 5]{PT}, retaining the number $m$ of fields explicitly.

\begin{theorem}\label{thin-thm:global}
For $u_\omega(n)=a_\omega(n)$ or $\mu_\omega(n)$, $N\ge1$, and
arbitrary complex $b_n$,
\begin{equation}\label{thin-eq:global}
 \sum_{\omega\in\HH}
 \left|\sum_{N\le n<2N} b_n u_\omega(n)\right|^2
 \ll_\eps X^{O(\kappa)+o(1)}N^\eps (N+mX^2)
                \sum_{N\le n<2N}|b_n|^2 .
\end{equation}
In particular $mX^2\ll X^{5/2}$ here.
\end{theorem}

\subsection{Norm coefficients within one field}

For vectors $v=(v_\omega)_{\omega\in\HHd}$ we first show that
\begin{equation}\label{thin-eq:localdual}
 \sum_{n\le M}\left|\sum_{\omega\in\HHd}v_\omega a_\omega(n)\right|^2
 \ll_\eps X^{O(\kappa)+o(1)} M^\eps(M+\sqrt{XM})\|v\|_2^2
 \qquad(M\ge1).
\end{equation}
For the contribution of primitive ideals at norms $\asymp H$,
the proof of Lemma~\ref{thin-lem:lattice} gives the operator norm
squared $\ll X^\kappa L^2(\sqrt X+H)$ for arbitrary coefficients
on the primitive ideals. By duality this also bounds the reverse
operator. Combining ideals of the same norm in the latter costs
at most $\max_{n\le2H}\tau(n)\ll_\eps H^\eps$ by Cauchy--Schwarz.
Dyadic summation gives the bound
$X^{O(\kappa)+o(1)} M^\eps(M+\sqrt X)\|v\|_2^2$ for the
primitive contribution. For general $n$ we sum over contents
$d$ with $d^2\mid n$. Squaring at a fixed $n$ costs another
divisor bound. Sum the primitive estimate with $M/d^2$ in
place of $M$ for $d\le\sqrt M$ and take smaller $\eps$ at the
intermediate steps to get \eqref{thin-eq:localdual}.

\subsection{A coefficient majorant and the ramified factors}

For $p\mid D$ denote by $\delta_p(D)$ its prime-discriminant
factor in $D$, and by $\pr_p$ the ramified prime of $K_D$. Put
\[
 \eta_\omega(p)=
   \omega(\pr_p)\chi_{D/\delta_p(D)}(p).
\]
Here $\chi_1=1$ and $\chi_d$ for a signed discriminant is the
Kronecker character. Both factors are signs since
$\pr_p^2=(p)$ and $p\nmid D/\delta_p(D)$. At 2 the factor
$\delta_2(D)$, when present, is one of $-4,8,-8$.

Fix two fields $D,D'$, possibly equal. Let $J$ consist of the
primes dividing both discriminants for which the two
prime-discriminant factors agree. For $e$ supported on $J$ extend
both $\eta_\omega$ and $\eta_{\omega'}$ completely multiplicatively.
For $\omega\in\HHd,\ \omega'\in\HH_{D'}$, define
\begin{equation}\label{thin-eq:kernel}
 C_{\omega,\omega'}(n)=
 \sum_{\substack{d^2 e r=n\\p\mid e\ \Rightarrow\ p\in J}}
  \chi_D(d)\chi_{D'}(d)\eta_\omega(e)\overline{\eta_{\omega'}(e)}
             a_\omega(r)\overline{a_{\omega'}(r)} .
\end{equation}
For each fixed $n$, this is a positive semidefinite kernel over
the whole family. Indeed at each fixed $d,e,r$ restrict to
discriminants divisible by the primes of $e$ and group them by
the tuple of their prime-discriminant factors there. On each group
the term is an outer product, with zero entries between groups.
In particular
\begin{equation}\label{thin-eq:psd}
 \left|\sum_{\omega\in\HH}v_\omega u_\omega(n)\right|^2
 \le\sum_{\omega,\omega'\in\HH}
        v_\omega\overline{v_{\omega'}} C_{\omega,\omega'}(n)
\end{equation}
for both choices of $u$. For $a_\omega$ keep $d=e=1$.
For $\mu_\omega$, the coefficients vanish when $n$ is divisible
by a cube. Otherwise $n=d^2r$ with $d,r$ squarefree and coprime,
and $\mu_\omega(n)=\mu(r)\chi_D(d)a_\omega(r)$ by the degree-two
Euler factors. Keep this $d,r$ and $e=1$.

An immediate consequence of \eqref{thin-eq:localdual} is the estimate
\begin{align}
 &\sum_{n\le M}\left|
       \sum_{\omega\in\HHd,\,\omega'\in\HH_{D'}}
       v_\omega\overline{v'_{\omega'}} C_{\omega,\omega'}(n)\right|
       \notag\\
 &\hspace{15mm}\ll_\eps X^{O(\kappa)+o(1)}
   M^\eps(M+\sqrt{XM})\|v\|_2\|v'\|_2 .\label{thin-eq:cross}
\end{align}
In fact for fixed $d,e$ in \eqref{thin-eq:kernel}, absorb the signs
into the vectors and apply Cauchy--Schwarz in $r$, using
\eqref{thin-eq:localdual} with $M/(d^2e)$ in both fields. Summing over
$d$ costs at most $O(\log(2M))$, and the sum of $e^{-1/2}$ is
$\prod_{p\in J}(1-p^{-1/2})^{-1}=X^{o(1)}$. For the latter compare
each large prime's factor with $p^\eps$. The same estimate holds
for the conjugate kernel by conjugation.

\begin{lemma}\label{thin-lem:biquad}
If $D\ne D'$ let $K=K_DK_{D'}$, $q_K=|\operatorname{disc}K|$.
Then
\begin{equation}\label{thin-eq:factor}
 \sum_{n\ge1}C_{\omega,\omega'}(n)n^{-s}
    = L_K(s,\Omega),\qquad
 \Omega=(\omega\circ\N_{K/K_D})
          (\overline{\omega'}\circ\N_{K/K_{D'}})
 \quad(\Re s>1).
\end{equation}
The character is unramified at all finite places. The completed
function is entire, with $q_K\le D^2D'^2$ and all four real-place
parameters zero.
For the fixed pair $D,D'$ its root number factors as a function
of $\omega$ times a function of $\omega'$, both of modulus one.
\end{lemma}
\begin{proof}
At a prime unramified in both fields let $\alpha,\beta$ and
$\alpha',\beta'$ be their local parameters. They are the two
prime-ideal values at a split prime and $1,-1$ at an inert prime.
The four products of a parameter and the conjugate of a primed
one give the Euler factor of $\Omega$. For example when both
primes are inert the compositum has two primes of degree two with
character one, giving $(1-p^{-2s})^{-2}$. With exactly one inert
there are two primes of degree two with character values the
squares of the split values, conjugated if appropriate. With
both split one has the four independent choices. The elementary
identity
\[
 \sum_{j\ge0}a_\omega(p^j)\overline{a_{\omega'}(p^j)}z^j
  =\frac{1-\chi_D(p)\chi_{D'}(p)z^2}
         {\prod_{\xi\in\{\alpha,\beta\},\,\xi'\in\{\alpha',\beta'\}}
                            (1-\xi\overline{\xi'}z)}
\]
with parameters taken with multiplicity follows by geometric
summation, also by continuity at repeated roots. The $d$ sum
in \eqref{thin-eq:kernel} cancels the numerator.

If only $K_D$ is ramified at $p$, its single parameter
$\omega(\pr_p)$ multiplies the two conjugate parameters of the
other field. This agrees with the norm maps, with two degree-one
primes in the split case and one degree-two prime in the inert case.
The reversed case is identical. Finally suppose both are ramified,
and write $u=\omega(\pr_p)\overline{\omega'(\pr'_p)}$.
If their prime-discriminant factors differ, the third quadratic
subfield is also ramified, so the inertia subgroup is the full
Klein group. This gives one Euler factor $(1-up^{-s})^{-1}$.
If the factors agree, the third field is unramified at $p$,
with splitting sign
$\chi_{D/\delta_p(D)}(p)\chi_{D'/\delta_p(D')}(p)=v$.
The inertia group has order two. There are two degree-one primes
when $v=1$ and one degree-two prime when $v=-1$, giving in both
cases $(1-up^{-s})^{-1}(1-uvp^{-s})^{-1}$ since $u^2=1$.
This is exactly the additional $e$ factor in \eqref{thin-eq:kernel}.

The discriminant bound follows by using the product of integral
bases to give an order in $K$. Both inducing characters are trivial
at the archimedean places. A norm twist of the trivial character
with these parameters would be trivial.
For an ideal $\om$ of $K_D$ extended to $K$, its norm back is
$\om^2$ and its norm to $K_{D'}$ is the extension of the rational
ideal $(\Nm\om)$. Thus triviality forces $\omega^2=1$, impossible
in $\HHd$. The unramified Hecke functional equation now applies
\cite{Tate}. Its root number at these even real places and with no
finite ramification is the value of the character on the different
or its inverse, according to convention. This follows also from
the local epsilon factors with the trace additive character, whose
finite local contributions for unramified characters are powers
of the uniformizer values. It is multiplicative in the two
characters pulled up to $K$.
\end{proof}

\subsection{The dual sum for different fields}

Let $W$ be a fixed nonnegative smooth majorant of $\one_{[1,2]}$
compactly supported in $(0,\infty)$. We claim for $D\ne D'$ that
\begin{align}
 &\left|\sum_{\omega\in\HHd,\,\omega'\in\HH_{D'}}
 v_\omega\overline{v'_{\omega'}}
       \sum_n W(n/N) C_{\omega,\omega'}(n)\right|
       \notag\\
 &\hspace{14mm}\ll X^{O(\kappa)+o(1)}
     \left(\sqrt{q_K}+\sqrt{XN}\right)\|v\|_2\|v'\|_2 .
       \label{thin-eq:pair}
\end{align}
Mellin inversion, shifting to $\Re s=-1$ and applying the
functional equation of Lemma~\ref{thin-lem:biquad}, give for the
inner sum, with $M_0=q_K/N$ and a root number $\epsilon_\Omega$,
\[
 \epsilon_\Omega \sqrt{q_K}
 \sum_{n\ge1}\frac{\overline{C_{\omega,\omega'}(n)}}{n}
  \frac{1}{2\pi i}\int_{(-1)}
\widehat W(s)(n/M_0)^s \mathcal G(s)\dd s,\qquad
 \mathcal G(s)=\left(\frac{\Gamma_\R(1-s)}{\Gamma_\R(s)}\right)^4.
\]
The product has four terms with multiplicity. There is no pole
in the contour shift for the original $L$-function. The displayed
series converges absolutely. For each dyadic block $M\le n<2M$,
$M\le M_0$, move the new integral to $\Re s=1/2$.
There are no numerator poles before $\Re s=1$.

Absorb the root number into the two vectors. Stirling's estimate
bounds $\mathcal G(s)$ polynomially in $3+|\Im s|$ on each of the
two lines of integration. As the factor is independent of the class
characters, we can apply \eqref{thin-eq:cross} inside the integral.

Since $\widehat W$ has rapid decay, a block contributes at most
\[
 X^{O(\kappa)+o(1)}M^\eps\sqrt{q_K}\,
 (M/M_0)^\sigma(1+\sqrt{X/M})\,\|v\|_2\|v'\|_2 ,
 \qquad
 \sigma=\begin{cases}1/2,&M\le M_0,\\-1,&M>M_0.\end{cases}
\]
Here $\eps$ may be arbitrarily small. Sum the first range using
$M_0\ll X^4$ and $\sqrt{q_K X/M_0}=\sqrt{XN}$.
The second range is a geometric tail, with the same bound also
when $M_0<1$. This proves \eqref{thin-eq:pair}.

\begin{proof}[Proof of Theorem~\ref{thin-thm:global}]
By duality and \eqref{thin-eq:psd} one can majorize the square norm
on the dual side by the corresponding sums with kernel $C$
and weight $W(n/N)$. For equal discriminants use \eqref{thin-eq:cross}
at $M\asymp N$. For distinct discriminants use \eqref{thin-eq:pair}
and $\sqrt{q_K}\le4X^2$. By Cauchy--Schwarz the squared sum of
the norms of the $m$ field vectors is at most $m$ times the
sum of their squared norms. The resulting operator bound is
\[
 \ll_\eps X^{O(\kappa)+o(1)}N^\eps
 \big(N+mX^2+m\sqrt{XN}\big).
\]
The last term is absorbed by the first two since $m\ll X$.
\end{proof}
\section{Exceptional characters in a thin family}\label{thin-sec:density}
We prove the prime trace estimate used in Corollary~\ref{cluster-cor:prime}.
Let $\lambda>8/5$ be fixed, and let $Y=X^\lambda$.

We write $\mu_\pi(n)=\mu_\omega(n)$ for the inverse coefficients. They
are sums of $\mu_{K_D}(\om)\omega(\om)$ over $\Nm\om=n$, with
$\mu_{K_D}$ the M\"obius function of ideals. Put
\[
 M_\pi(s;Z)=\sum_{n\le Z}\frac{\mu_\pi(n)}{n^s},
 \qquad
 B_\pi(s;Z)=\sum_{n>Z}\frac{\mu_\pi(n)}{n^s}\quad(\Re s>1).
\]
We will use the following two versions of a pair of bounds,
uniform for $t\in\R$,
\begin{align}
 \sum_{\pi\in\mathcal U}|B_\pi(1+\kappa+it;Z)|^2
      &\ll X^{O(\kappa)+o(1)},\label{thin-eq:tailU}\\
 \sum_{\pi\in\mathcal U}|M_\pi(1/2+it;Z)|^2
      &\ll Z X^{O(\kappa)+o(1)}.\label{thin-eq:headU}
\end{align}
For the first version, $\mathcal U\subseteq\HHd$ is any subset in
one field and $Z=\sqrt X$. Lemma~\ref{thin-lem:lattice} gives these
estimates by dyadic subdivision. For instance, the bound for a
block $n\asymp N$ in \eqref{thin-eq:tailU} is
\[
 \ll X^\kappa L^2(1+\sqrt X/N)N^{-2\kappa}\log^3(2N).
\]
The sum of its square roots over the blocks $N\ge Z$ costs at
most $X^{\kappa/2}$ times a fixed power of $L$.

For the second version, $\mathcal U\subseteq\HH$ is arbitrary
and $Z=X^{5/2}$. Apply Theorem~\ref{thin-thm:global} at $\eps=\kappa$ to
each block. In the tail, $N\ge Z$, the result is
$\ll X^{O(\kappa)+o(1)}N^{-\kappa}$ for the squared norm.
For the head at $N\le Z$, it is $\ll X^{O(\kappa)+o(1)}Z$.
Summing the square roots gives \eqref{thin-eq:tailU} and
\eqref{thin-eq:headU}. All these bounds allow arbitrary subsets on
the left side.

Let $0\le d\le 1/2-\kappa$. Write $B_D(d)$ for the number of
$\omega\in\HHd$ for which $L(s,\omega)$ has at least one zero
$\rho=\beta+i\gamma$ with $\beta\ge 1-d$, $|\gamma|\le X^\kappa$.
Put $B(d)=\sum_D B_D(d)$.
\begin{proposition}\label{thin-prop:density}
For this range,
\[
 B_D(d)\ll X^{2d/(1+2d)+O(\kappa)+o(1)},\qquad
 B(d)\ll X^{7d/(1+2d)+O(\kappa)+o(1)} .
\]
Consequently
\begin{equation}\label{thin-eq:envelope}
 B(d)\ll X^{f(d)+O(\kappa)+o(1)},\qquad
 f(d)=\min\left(\frac{7d}{1+2d},\ \frac12+\frac{2d}{1+2d}\right).
\end{equation}
\end{proposition}
\begin{proof}
We adapt the zero detection argument of \cite[Section 7]{PT} to
the two choices of $Z$. Select one such zero per character in $\mathcal U$, the
set of the offending characters either in one field or in the full
family. We may suppose this set is nonempty. Let $2\le V\le X^{10}$.
Mellin inversion and a shift, with $s_1=1+\kappa$, give
\begin{align*}
 \e^{-1/V}
   &=\frac{1}{2\pi i}\int_{(s_1)}
       L(s,\pi)B_\pi(s;Z)\Gamma(s-\rho)V^{s-\rho}\dd s\\
   &\quad+\frac{1}{2\pi i}\int_{(1/2)}
       L(s,\pi)M_\pi(s;Z)\Gamma(s-\rho)V^{s-\rho}\dd s .
\end{align*}
Indeed $L(M+B)=1$ on the first line of integration, and the pole
at $s=\rho$ of the gamma function is canceled in shifting the
$LM$ part. No other poles are crossed. The estimates of Stirling,
the polynomial growth of these $L$-functions in vertical strips
from their functional equation, and the polynomial lengths
$Z\ll X^4$ allow both integrals to be truncated at $|\Im s|\le
X^{2\kappa}$ with error $O_\kappa(X^{-10})$. On the first line
$|L(s,\pi)|\le\zeta(s_1)^2\ll L^2$ and $|\Gamma(s-\rho)|\ll L$.
On the second line the gamma factor is $O_\kappa(1)$, since
$\beta\ge1/2+\kappa$.

For at least one of the two integrals the absolute value is bounded
below by an absolute constant. For characters using the first,
square before summing and use Cauchy--Schwarz in the integration
variable and \eqref{thin-eq:tailU}. For those using the second, sum
absolute values and apply Cauchy--Schwarz over the characters,
\eqref{thin-eq:headU} and Lemma~\ref{thin-lem:lattice}. The ranges of
integration and $V^{2\kappa}$ cost at most $X^{O(\kappa)}$.
We obtain
\begin{equation}\label{thin-eq:detect}
 |\mathcal U|\ll X^{O(\kappa)+o(1)}
  \left(V^{2d}+V^{-1/2+d}(Z X^r)^{1/2}\right),
\end{equation}
where $r=1/2$ in one field and $r=1$ for the full family.
In the latter case the central mean square is bounded by summing
Lemma~\ref{thin-lem:lattice} over all fields.

Choose $V=(Z X^r)^{1/(1+2d)}$, which lies in the allowed range.
The two terms then both equal $(Z X^r)^{2d/(1+2d)}$.
The two choices give $Z X^r=X$ and $X^{7/2}$ respectively, proving
the bounds. Summing the first over at most $m\ll X^{1/2}$ fields
gives \eqref{thin-eq:envelope}.
\end{proof}

\begin{remark}
We count characters in Proposition~\ref{thin-prop:density}. A standard
zero count in intervals of height one for a degree-two $L$-function
is $O(\log(Q_\pi(3+|t|)^2))$ \cite[Chapter 5]{IK}. Thus for
$|\gamma|\le X^\kappa$, counting all such zeros with multiplicity
costs an additional $O(X^\kappa L)$. The estimates above are
uniform on any finite grid of $d$ in the indicated range.
\end{remark}

The two branches of $f$ meet at $d=1/8$, and
\[
 \max_{0<d\le1/2}\frac{f(d)-1/2}{d}=\frac85.
\]
On the first branch the derivative of the ratio is
$1/(2d^2)-14/(1+2d)^2>0$ up to $1/8$. On the second it is
negative. As $f(0)=0$, there is a $c_\lambda>0$ with
\begin{equation}\label{thin-eq:strict}
  f(d)-\lambda d\le1/2-c_\lambda\qquad(0\le d\le1/2).
\end{equation}
We choose $\kappa$ sufficiently small in terms of $\lambda$.
Let $P=\pi(2Y)-\pi(Y)\asymp_\lambda Y/L$. Choose smooth functions
$w_-,w_+$, supported on $[1/2,3]$, satisfying
\[
 0\le w_-\le \one_{(1,2]}\le w_+\le1,\qquad
 \|w_\pm^{(j)}\|_\infty\ll_j X^{j\kappa/2}.
\]
Take them equal to the indicator except within $O(X^{-\kappa/2})$
of its two endpoints, using a fixed smooth transition rescaled by
this width. For $w$ equal to either function and $\omega\in\HHd$
write
\[
 B(\omega,w)=\frac1P\sum_{q\ {\rm split}}w(q/Y)
                    \big(\omega(\pr)+\omega(\bar\pr)\big).
\]
The sum uses rational primes split in $K_D$ with $\pr\mid q$.
\begin{lemma}\label{thin-lem:trace}
For some $c>0$ depending only on $\lambda$,
\[
 \sum_{\omega\in\HH}|B(\omega,w)|\ll_\lambda X^{1/2-c}.
\]
\end{lemma}
\begin{proof}
We record the explicit-formula bound used here. With $\rho$ running
over nontrivial zeros of $L(s,\omega)$,
\begin{equation}\label{thin-eq:explicit}
 |B(\omega,w)|\ll
   \sum_{|\Im\rho|\le X^\kappa}Y^{\Re\rho-1}
             +Y^{-1/2}X^{O(\kappa)+o(1)}+X^{-10}.
\end{equation}
To see it, set $g(v)=w(v)/\log(Yv)$ on the support, extended by
zero elsewhere. The Mellin transform satisfies, uniformly on
$-1/2\le\sigma\le2$,
\[
 |\widehat g(\sigma+it)|
   \ll_{j,\lambda} L^{-1}
        \min(1,X^{j\kappa/2}(1+|t|)^{-j}),
\]
by integration by parts. Integrate
$-L'(s,\pi)\widehat g(s)Y^s/L(s,\pi)$ first on $\Re s=2$
and then on $\Re s=-1/2$. The finite coefficients at split primes
are $\big(\omega(\pr)+\omega(\bar\pr)\big)\log q$ and those at
inert primes vanish. Prime powers cost $O(Y^{1/2}L^2)$ before
division by $P$, by the local parameter bound, and ramification
costs $O(L)$. The shifted logarithmic derivative is
$O(\log(Q_\pi(3+|t|)^2))$ by the functional equation and the
absolutely convergent series on the line $3/2$. The trivial zeros
in the strip have real part zero and total multiplicity at most
two. The usual explicit formula \cite[Chapter 5]{IK}, or the
shift along horizontal lines avoiding zeros, now gives the first
sum of \eqref{thin-eq:explicit} and a zero tail. The zero count in
the remark following Proposition~\ref{thin-prop:density} and any sufficiently large $j=j(\kappa)$
make this tail $O(X^{-10})$ after division by $P$.

The aggregate cost of zeros with $\Re\rho<1/2+2\kappa$ is
$\ll X^{1-\lambda/2+O_\lambda(\kappa)+o(1)}$ since $|\HH|\ll X$.
This and the other errors in \eqref{thin-eq:explicit} have a power
saving over $\sqrt X$, since $\lambda>1$. Divide the remaining
$d=1-\Re\rho$ into intervals of length at most $\kappa$,
with upper endpoints $d_j\le1/2-\kappa$.
Proposition~\ref{thin-prop:density} and the multiplicity estimate give
a contribution per interval at most
\[
 X^{f(d_j)-\lambda d_j+O_\lambda(\kappa)+o(1)}.
\]
Now apply \eqref{thin-eq:strict}, choosing $\kappa$ small. This proves
the lemma.
\end{proof}

\end{document}